\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.5in,vmargin=28.5mm,hcentering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs,needspace}
\usepackage{tikz}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{26,64,108}
\definecolor{otblue}{HTML}{0072B2}
\definecolor{otorange}{HTML}{E69F00}
\definecolor{otteal}{HTML}{009E73}
\definecolor{otgray}{HTML}{5A5A5A}
\usepackage[colorlinks,linkcolor=linkblue,citecolor=black,urlcolor=linkblue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\newcounter{proofstep}
\AddToHook{env/proof/begin}{\setcounter{proofstep}{0}}
\newcommand{\proofstep}[1]{%
  \par\Needspace{4\baselineskip}\smallskip\noindent\stepcounter{proofstep}%
  \textbf{Step~\theproofstep.} \textit{#1.}\enspace\ignorespaces}
\newcommand{\technique}[1]{\textbf{#1}}
\newtheorem*{maintheorem}{\hyperref[thm:main]{Theorem~\ref*{thm:main}}}
\newtheorem*{informalgrowth}{\hyperref[thm:growth]{Theorem~\ref*{thm:growth}}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\own}{\operatorname{own}}
\newcommand{\pool}{\operatorname{pool}}
\newcommand{\score}{\operatorname{score}}
\newcommand{\net}{\operatorname{net}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\hypersetup{pdfkeywords={Combinatorial auctions, universal truthfulness, XOS valuations, subadditive valuations, communication complexity},pdfauthor={Tingyi Lin, Yichen Shi, Hongrui Xie},pdftitle={The Communication Cost of Beating Bundling in Universally Truthful Combinatorial Auctions}}

\begin{document}

\title{\vspace*{72pt}The Communication Cost of Beating Bundling\\ in Universally Truthful Combinatorial Auctions}
\author{%
  \Large Tingyi Lin\thanks{Tropic Research Institute and UIUC.
    \texttt{tingyi3 [at] illinois [dot] edu}}
  \and
  \Large Yichen Shi\thanks{Zhongnan University of Economics and Law.
    \texttt{shiyichen [at] stu [dot] zuel [dot] edu [dot] cn}}
  \and
  \Large Hongrui Xie\thanks{Marshall School of Business, University of Southern California.
    \texttt{hongruix [at] usc [dot] edu}}}
\date{}
\maketitle

\vspace{26pt}
\begin{abstract}
With \(n\) bidders, selling all items to the highest bidder at the
second-highest bid guarantees a fraction \(1/n\) of optimal welfare,
the largest possible sum of bidders' values. Can a universally truthful
auction do better by splitting the items? Such an auction draws a
deterministic auction independently of the bids. In every draw, each
bidder maximizes her value less her payment by reporting truthfully.
Can these auctions guarantee a constant fraction with polynomial communication,
however many bidders there are? Ron et al.~\cite{rtwz24} call this a major
open problem for subadditive valuations, under which two sets of items
together are never worth more than the sum of their separate values.

\textbf{No universally truthful auction with polynomial communication
guarantees a positive constant fraction for all numbers of bidders.}
For every fixed number of bidders, any fixed improvement over the
bundling guarantee in expected welfare on every input requires
exponentially many bits in the number of items. When the number of
bidders can vary, the worst-case ratio of optimal to expected welfare
grows at least as fast as the triple logarithm of the number of items.

These lower bounds hold even for XOS valuations, which assign each
bundle the maximum of finitely many sums of nonnegative item values.
Integer values bounded by the cube of the number of items suffice.
Already for three bidders this rules out a half guarantee on the
larger domain of subadditive valuations, answering Dobzinski's
question~\cite{dob26}.

For each fixed number of bidders we construct one distribution for
all deterministic truthful auctions within the communication budget.
We vary the value of one item while keeping the bidder's options
fixed. Comparing how often she gets that item lets us bound the
expected weight she obtains from her own supply by the expected
weight she takes from a common pool, up to a small error. The pool
can be allocated only once.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Alice, Bob, and Carol run airlines and bid for a hundred landing slots.
Ask each of them what all hundred are worth. The highest bidder gets
every slot and pays the second-highest bid. In this \emph{second-price
auction} each bidder does best by telling the truth. No division of the
slots is worth more than the three bids combined, so the winner's value
is at least a third of the best possible total. When the airlines need
different slots, serving all three can be worth three times as much.
As the number of slots grows, how many bits must a truthful auction
exchange to guarantee \(34\%\)?

Each airline chooses among many timetables. A timetable puts a dollar
value on every slot it uses, and a set of slots is worth the most that
a single timetable can earn from it. A hundred slots form more than
\(10^{30}\) sets, too many to report a value for each.

In general \(n\) bidders compete for \(m\) distinct items. A bidder's
\emph{valuation} gives a value to every set of items, called a
\emph{bundle}. Larger bundles are worth at least as much, and the empty
bundle is worth nothing. A valuation is \emph{additive} if a bundle is
worth the sum of its items' values. It is \emph{XOS} if it is the
maximum of finitely many additive valuations, as with the best of
several timetables. It is \emph{subadditive} if two bundles together
are never worth more than the sum of their separate values. Every XOS
valuation is subadditive. \emph{Welfare} is the sum of the bidders'
values for what they receive. The auction may leave items unsold.

A deterministic auction is \emph{truthful} if each bidder maximizes her
value less her payment by reporting her true valuation, whatever the
others report. A \emph{universally truthful} auction draws a
deterministic truthful auction at random, independently of the bids.
The bidders may exchange arbitrary messages, and computation is free.
The \emph{communication} of an auction is the worst-case number of
bits needed to determine the allocation. We use integer bundle
values between zero and \(m^3\). Thus a bid for all the slots costs
only logarithmically many bits.

Without incentives, a polynomial number of bits suffices for about
\(63\%\) of optimal welfare for XOS bidders~\cite{dns10} and half
for subadditive bidders~\cite{fei09,rtwz24}. Could even a small
part of this advantage over bundling survive truthfulness?

A \emph{value query} asks for the value of one bundle. A
\emph{demand query} quotes item prices and asks for a bundle
maximizing value less the sum of its prices.
Agrawal~\cite[Theorem~1 and Section~9]{agr26} rules out a
constant guarantee for universally truthful auctions using only
polynomially many such queries and asks whether arbitrary messages
can do better. Even a short message can
reveal information that these queries miss. Our proof uses an
auxiliary list of prices determined by the other bidders' reports.
On the hard inputs this list supports a bidder's choice among
nonempty bundles whenever she receives one. We bound how much the
joint distribution of the list and specified tests and labels changes when
we replace certain random bits in the other reports. We then vary
one item's value while holding the list fixed.

\subsection{Our Results}\label{sec:results}

\begingroup
\setlength{\fboxrule}{.55pt}
\setlength{\fboxsep}{8pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{maintheorem}[Main Theorem, informal]
Fix the number of bidders \(n\ge2\) and any \(\varepsilon>0\). Suppose a
universally truthful auction for bidders with XOS valuations guarantees,
in expectation, a fraction \(1/n+\varepsilon\) of optimal welfare on
every input. Once the number \(m\) of items is large enough, the auction
must exchange \(2^{\Omega(m)}\) bits on some input. The constant in the
exponent depends only on \(n\) and \(\varepsilon\).
\end{maintheorem}
\begin{informalgrowth}[Growing numbers of bidders, informal]
For some numbers of bidders growing with \(m\), every universally
truthful auction for XOS valuations with polynomial communication
loses a factor of order at least \(\log\log\log m\) on some input.
\end{informalgrowth}
\end{minipage}}\par
\endgroup\vspace{4pt}

\smallskip
\noindent See \hyperref[thm:main]{Theorem~\ref*{thm:main} in Section~\ref*{sec:main}}
and \hyperref[thm:growth]{Theorem~\ref*{thm:growth} in Section~\ref*{sec:growth}}
for the formal statements. For each fixed number of
bidders, no fixed improvement over a single bundle is affordable.
With three bidders a third of the optimum costs logarithmically many
bits. Any larger fixed fraction, be it \(34\%\) or \(99\%\), costs
exponentially many bits for sufficiently many items. Selling one
bundle therefore attains the best constant guarantee.

This constant tends to zero as the number of bidders grows. Eleven
bidders already rule out \(10\%\), and no positive constant works for
every number of bidders.

Both bounds carry over to subadditive valuations, because an auction for
subadditive bidders must also serve XOS bidders. They hold even if the
auction only has to determine who gets what. For fixed \(n\) and any fixed
\(\varepsilon>0\), the distribution of hard inputs is independent
of the auction. For all large \(m\) we construct one distribution
of valuations on which every deterministic truthful auction that
exchanges too few bits obtains less than a fraction \(1/n+\varepsilon\)
of the expected optimum (Proposition~\ref{prop:distribution}). A random draw
among such auctions satisfies the same average bound.

\subsection{Why the Results Matter}\label{sec:meaning}

Can one fraction work for all \(n\)?
Assadi, Kesselheim, and Singla~\cite[Section~6]{aks21} ask whether
truthful auctions can achieve a constant approximation. Ron, Thomas, Weinberg, and
Zhang~\cite[p.~5]{rtwz24} call the same question \textquotedblleft a
major open problem.\textquotedblright{} Agrawal~\cite[Section~9, Question~3]{agr26}
answered the question for universally truthful auctions with a
polynomial number of value and demand queries and asked whether
arbitrary messages allow a constant guarantee.
Theorem~\ref{thm:growth} rules this out.

What is the best guarantee for a fixed number of bidders?
Agrawal~\cite[Section~9, Question~5]{agr26} asks for the exact
factor in the query model. His bound of \(6/n\) leaves open whether
one can improve on bundling, even for three bidders. Theorem~\ref{thm:main}
also gives the sharp constant \(1/n\) for polynomially many value
and demand queries under his tie convention. Indeed, fix the draw
and publish the answers in order. Everyone can reconstruct the next
query, including the prices and tie rule, from the draw and the
previous answers. Under this convention the order
for breaking ties depends only on the query and its history. A value answer costs \(\ceil{\log_2(m^3+1)}\)
bits and a demand answer costs \(m\) bits. This implements the same
allocation on the entire finite domain, with the original payment
rule and therefore the same incentives. A value query to each
bidder suffices for bundling.

Dobzinski~\cite{dob26} asks whether a deterministic truthful auction
with polynomial communication can guarantee half of optimal welfare for
subadditive bidders. For two bidders, selling one bundle does. For three
the answer is no, because every fixed fraction above one third is out of
reach (Corollary~\ref{cor:constant}).

What does truthfulness cost? Table~\ref{tab:cost} compares the
best constant for universally truthful auctions with guarantees
available when bidders follow instructions. With ten XOS bidders the
latter guarantee exceeds \(65\%\), whereas the best truthful constant
is \(10\%\).

\begin{table}[htbp]
\centering
\caption{Welfare guarantees with polynomial communication, rounded
to the nearest percentage point. The last column asks for a constant
independent of the number of bidders. The truthful rows give the
best constants as the number of items grows, by
Theorem~\ref{thm:main} and bundling.}\label{tab:cost}
\medskip
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}llcccc@{}}
\toprule
& & \multicolumn{4}{c}{Number of bidders} \\
\cmidrule(l){3-6}
Valuations & Bidders & \(2\) & \(3\) & \(10\) & any \\
\midrule
XOS & follow instructions~\cite{dns10} & \(75\%\) & \(70\%\) & \(65\%\) & \(63\%\) \\
& respond to incentives & \(50\%\) & \(33\%\) & \(10\%\) & \(0\) \\
\addlinespace
Subadditive & follow instructions~\cite{fei09,rtwz24} & \(50\%\) & \(50\%\) & \(50\%\) & \(50\%\) \\
& respond to incentives & \(50\%\) & \(33\%\) & \(10\%\) & \(0\) \\
\bottomrule
\end{tabular*}
\end{table}

The first row uses the expected fraction
\(1-(1-1/n)^n\) of Dobzinski, Nisan, and Schapira~\cite[Theorem~3.2]{dns10}.
Their algorithm first assigns fractions of bundles to bidders by
solving the configuration linear program. It then samples one bundle
per bidder and asks for additive item weights supporting that bundle.
The program has one capacity constraint for each bidder and each
item, with zero-one coefficients and integer objective coefficients
at most \(m^3\). A demand query to each bidder separates the dual constraints
at given item prices, since each bidder can find the bundle with
greatest surplus and report it and its value. The ellipsoid method
therefore recovers an optimal solution of polynomial support using
polynomial communication. A bidder can also send a short supporting
valuation for a requested bundle. Among nonnegative item weights
whose sum on every bundle is at most its value and that attain
equality on the requested bundle, she chooses a vertex. This set
is nonempty by the XOS definition and bounded by singleton values.
The determinant bound for zero-one matrices gives polynomial bit
length. Local computation and public sampling from the resulting
rational distributions are free.

For subadditive bidders we use the deterministic communication
statement of Ron et al.~\cite[Theorem~4.2]{rtwz24}, based on
Feige~\cite{fei09}. Their precision convention covers our integer
inputs. A truthful auction can achieve the optimum
by full disclosure at an exponential cost (Section~\ref{sec:model}).

\subsection{A Pool That Nobody Needs}\label{sec:pool}

Fix what Bob and Carol report. If two reports of Alice gave her the
same slots at different prices, she would prefer the cheaper one.
The prices of the sets she can obtain form her \emph{menu}.
She receives a set maximizing value minus price.

We need only preserve Alice's choice among nonempty sets when she
receives one. On our hard inputs, Lemma~\ref{lem:menus} does this
with an auxiliary price list. If an auction communicates at most
\(C\) bits, an index of \(C+m\) bits suffices to specify the list.
The index can convey only a limited amount of information about the
reports of Bob and Carol.

Why should short messages limit welfare? Give each of the three airlines
its own set of slots, all equally valuable. Add a fourth set of the same
size that no airline needs, the \emph{pool}. We take this idea from
Agrawal~\cite{agr26}. Suppose Alice's menu cannot
tell her own slots from the pool, and suppose she buys slots of both
kinds with the same eagerness. If she gets \(40\%\) of her own set, she
also buys \(40\%\) of the pool. The same holds for Bob and Carol. But
each slot in the pool can be sold only once, so the three percentages
add up to at most \(100\). All three airlines together get no more than
one of their three sets (Figure~\ref{fig:pool}). With \(n\) bidders
they get no more than one of \(n\) sets, which is the fraction
\(1/n\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  every node/.style={font=\small},
  frame/.style={draw=otgray,line width=.6pt},
  link/.style={-latex,draw=otgray,line width=.6pt}]
\def\len{3.6}   
\def\hgt{.62}   
\def\sep{5.1}   
\def\poolx{5.1} 
\def\pooly{-1.95}
\foreach \name/\share/\col [count=\c from 0] in
  {Alice/40/otblue,Bob/35/otorange,Carol/25/otteal}{
  \begin{scope}[xshift=\c*\sep cm]
    \fill[\col!35] (0,0) rectangle (\share/100*\len,\hgt);
    \draw[frame] (0,0) rectangle (\len,\hgt);
    \node at (\share/200*\len,.5*\hgt) {\(\share\%\)};
    \node[above] at (.5*\len,\hgt) {\name's own slots};
    \coordinate (from-\name) at (\share/200*\len,0);
  \end{scope}}
\foreach \name/\a/\b/\col in
  {Alice/0/40/otblue,Bob/40/75/otorange,Carol/75/100/otteal}{
  \fill[\col!35] (\poolx+\a/100*\len,\pooly)
    rectangle (\poolx+\b/100*\len,\pooly+\hgt);
  \coordinate (to-\name) at (\poolx+\a/200*\len+\b/200*\len,\pooly+\hgt);}
\node at (\poolx+.2*\len,\pooly+.5*\hgt) {\(40\%\)};
\node at (\poolx+.575*\len,\pooly+.5*\hgt) {\(35\%\)};
\node at (\poolx+.875*\len,\pooly+.5*\hgt) {\(25\%\)};
\draw[frame] (\poolx,\pooly) rectangle (\poolx+\len,\pooly+\hgt);
\node[below] at (\poolx+.5*\len,\pooly) {the pool, which no airline needs};
\foreach \name in {Alice,Bob,Carol}{\draw[link] (from-\name) -- (to-\name);}
\end{tikzpicture}
\caption{Each airline buys the same share of its own slots and of the
pool. The shares of the pool add up to at most \(100\%\). So the three
airlines together get no more than one of their three
sets.}\label{fig:pool}
\end{figure}

\subsection{Why the Results Are Unexpected}\label{sec:unexpected}

Three XOS bidders who follow instructions can be guaranteed \(70\%\) of
optimal welfare, more than twice what a single bundle secures.
Truthfulness should cost something, but one would expect part of this
advantage to survive. The auction can ask millions of questions, react
to every answer, and set a separate price for every set of slots. It
only has to improve on one third by a percentage point.

Earlier bounds left ample room for this. For two XOS bidders,
the asymptotic upper bound of Assadi et al.~\cite{aksw20} in their
communication model was \(179/240\) for deterministic truthful auctions,
just below the \(75\%\) available without incentives. For three or more XOS bidders, Ron et
al.~\cite[p.~3]{rtwz24} found it \textquotedblleft still plausible that
truthful mechanisms are just as powerful as non-truthful
protocols.\textquotedblright{}

Nor does the picture of the pool settle the matter. The auction knows a
great deal about Bob and Carol when it sets Alice's prices, and she has
no reason to buy slots that she does not need. The next subsection
explains how we choose the valuations so that she buys them anyway.

\subsection{Ideas of the Proofs}\label{sec:ideaexample}

How can we keep Alice's price list from identifying the pool?
Every airline has a secret \emph{name}, a long random string.
A \emph{test} is a random bit indexed by a slot and the names of a
group of airlines. We arrange slots in \emph{scales} of increasing
weight. Pool slots must pass all the designated tests at lower
scales. Alice's own slots need pass only the ones for groups without
her. Bob and Carol each hold a long list of candidates for her name.
Section~\ref{sec:menu} shows that we can replace the tests involving
Alice in their reports by fresh copies at little cost in total
variation. The comparison keeps the ownership labels, Alice's
true test data and the index of her price list in the joint law.

Why should Alice buy from the pool? Consider two scales with weights
\$1 and \$100. In this illustration, regular slots of the second
scale are a hundred times as rare. A pool slot of that scale gives
Alice \$2. She might still buy a \$1 slot of her own and leave the
pool slot unsold, since their prices can differ. Table~\ref{tab:scales}
gives an example.

We give a small share of her own slots at the higher scale a
\emph{discounted} value of only \$1. The price difference now affects which of her \$1 slots
she buys. Because the tests of Bob and Carol help identify the
scale, those tests can help her predict her purchases.

\begin{table}[htbp]
\centering
\caption{A menu that charges by scale. Alice buys her regular slots and
nothing from the pool. The discounted slots give this menu away, because
Alice buys slots worth \$1 at one scale and not at the
other.}\label{tab:scales}
\medskip
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Slot & Worth to Alice & Price & Bought? \\
\midrule
Her own, \$1 scale & \$1 & \$0.50 & yes \\
Her own, \$100 scale & \$100 & \$50 & yes \\
Her own, \$100 scale, discounted & \$1 & \$50 & no \\
Pool, \$100 scale & \$2 & \$50 & no \\
\bottomrule
\end{tabular*}
\end{table}

We call Alice's choice of names and predictions a \emph{plan}.
Each of her timetables includes a prediction of which slots
she will get. A small bonus rewards accurate predictions.
For a fee the timetable may use additional names to read more tests.
If Alice's plan is nearly optimal and uses too few names to read
the tests that separate two scales, access to those tests cannot
improve her predictions by much. This bounds the fall in the average
purchase rate of her \$1 slots between the scales.

We can now change a discounted slot into a pool slot at the higher
scale. We hold the price list and the other slots fixed. In a given
timetable the coefficient of this same slot rises from \$1 to \$2,
so a maximizing set that contained it cannot lose it. The comparison
of purchase rates lets us add up such inequalities across scales.
Section~\ref{sec:ideas} explains which scales to pair.

For more bidders we need more scales. In the construction for
Theorem~\ref{thm:growth}, the highest weight grows like three nested
exponentials of \(n\). We need enough items for even the highest
scale to be well represented. This gives the three logarithms in
the bound of Section~\ref{sec:growth}.

\subsection{Limits of Existing Arguments and Related Literature}\label{sec:limits}

\paragraph{Posted prices and queries.}
In the full-revelation model of Qiu and
Rubinstein~\cite[Definition~3.5 and Theorem~2.2]{qr26}, a seller
visits bidders one at a time, possibly in an adaptive order, and
posts item prices. After serving each bidder the seller learns her
whole valuation. Even with this information the worst-case loss
for XOS bidders is of order at least \(\log\log\log m\).
Our bound and theirs concern different classes. Full revelation can
require more communication than we allow, while our auctions can
revisit bidders and offer arbitrary bundle prices.

Agrawal~\cite[Theorem~1]{agr26} considers all universally
truthful auctions with at most \(\exp(m^{1/40})\) value and demand
queries. If there are \(2\le n\le\frac18\log\log\log m\) bidders, such an
auction obtains at most \(6/n\) of the optimum on some input. Several
ingredients of our hard inputs come from these papers. Qiu and
Rubinstein hide information behind random names, give the bidders lists
of possible names, and reward predictions by a quadratic bonus. Agrawal
adds items that no bidder needs and that all of them are drawn to buy.

The demand queries in both arguments use item prices. When messages are arbitrary, a menu
can price all \(2^m\) bundles separately. Agrawal~\cite[Section~9]{agr26}
points to another obstacle, \textquotedblleft A protocol can ask a bidder
directly for the signals in her clauses.\textquotedblright{} We instead count
the auxiliary price lists that support the allocations on our inputs. We therefore bound
how the distribution of a list changes jointly with the true tests
(Section~\ref{sec:menu}). We then hold the price list fixed and ask how
often the bidder gets the same item under different values
(Section~\ref{sec:fixed}), so we never need to know what the prices look
like. To reach the exact constant \(1/n\), we use tests for groups of
every size and match almost all scales one to one.

\paragraph{Counting menus.}
Dobzinski~\cite[Theorem~2.3]{dob16} bounds the number of menus
in terms of communication for allocations and payments. For two XOS bidders, the reduction used by Assadi,
Khandeparkar, Saxena, and Weinberg~\cite{aksw20} preserves
approximation guarantees in a simultaneous protocol, where the
bidders send messages without seeing one another's messages.
Assadi et al.'s Theorem~2.1 rules out every fixed fraction above \(179/240\)
for deterministic truthful auctions with polynomial communication
in their model. A lower bound for simultaneous protocols alone
cannot reach one half. Braverman, Mao, and Weinberg~\cite[Theorem~F.1]{bmw18}
give simultaneous protocols achieving any fixed fraction below
\(23/32\) for two XOS bidders.

Ron et al.~\cite[Theorem~4.1]{rtwz24} consider three bidders whose
valuations are subadditive or single-minded. A single-minded bidder
values a bundle only if it contains a specified set, in which case
her value is fixed. On this larger domain a deterministic truthful
auction guaranteeing \((\sqrt3-1)/2+12/\log m\) requires
\(\exp(\Omega(\sqrt m/\log m))\) bits in their model, which counts
payments. Our three-bidder lower bound uses XOS valuations alone.

\paragraph{Restrictions on the auction.}
One can maximize welfare over a fixed family of allocations and
charge each bidder the loss imposed on the others. For this class,
Dobzinski and Nisan~\cite[Theorem~2.1]{dn11} show that with
\(O(\exp(m^{1/15}))\) bits the approximation factor is
\(\Omega(\min\{n,m^{1/6}\})\) even for submodular bidders.
A valuation is submodular if the marginal value of adding an item
does not increase when the starting set grows.
Qiu and Weinberg~\cite[Theorem~1.3]{qw24} give a complementary
upper bound. For \(k=\Omega(\log m)\) up to \(m\), their mechanism
achieves factor \(O(\sqrt{m/k})\) with \(2^{O(k)}\) communication
under their conventions, even for subadditive bidders.

For fixed \(n\), the \(1/n\) threshold also appears in the work of
Buchfuhrer et al.~\cite[Theorem~1.2]{bdf10} on randomized
maximal-in-weighted-range mechanisms. Each draw fixes a set of
lotteries over which the mechanism maximizes expected welfare.
Each lottery implements a specified allocation with some probability
and otherwise leaves all items unsold. Even for submodular bidders,
any fixed improvement over \(1/n\) in polynomial time within this
class would imply \(\mathrm{NP}\subseteq\mathrm{P/poly}\).
Their class allows mechanisms truthful only in expectation.
Theorem~\ref{thm:main} gives an unconditional communication lower
bound for all universally truthful auctions on XOS valuations,
with unlimited local computation.

A different restriction requires optimal play against arbitrary
strategies of the other bidders, including messages inconsistent
with any report~\cite{drv22,qiu26}. We use the direct reporting
condition of Section~\ref{sec:model}.

\paragraph{Communication and competition.}
Nisan and Segal~\cite{ns06} study the communication required for
efficient allocations. For two subadditive bidders,
Ezra et al.~\cite[Theorem~5.1]{efntw19} give a communication lower
bound for beating half the optimum. The pattern of competition
also matters. In the multigraph model, each item has two specified
potential bidders. For subadditive valuations Christodoulou,
Koutsoupias, Kov\'acs, and Vlachos~\cite[Corollary~22]{ckkv26}
give a deterministic truthful half approximation with polynomial
communication in that model. In our inputs all bidders can compete
for the same pool.

\section{Model}\label{sec:model}

A seller has one copy of each of \(m\) items. Each of \(n\) bidders
privately knows what every set of items is worth to her. Each bidder wants to
maximize her value for her allocation less her payment. The auction
maps reports to bundles and payments. We count the bits bidders
exchange to learn their own bundles. The seller knows nothing about the valuations
in advance. We judge an auction by the total value of the items to
those who receive them.

\paragraph{Valuations.}
Let \(M\) be the set of items and \(N=\{1,\ldots,n\}\) the set of
bidders. Bidder \(i\)'s valuation \(v_i\) assigns a value
\(v_i(S)\ge0\) to every bundle \(S\subseteq M\), with
\(v_i(\emptyset)=0\) and \(v_i(S)\le v_i(T)\) for \(S\subseteq T\).
It is XOS if it is the maximum of finitely many additive valuations
with nonnegative item values. Suppose one timetable earns \(3\) from
the first slot and \(1\) from the second, and another timetable earns
\(2\) from each. The first slot alone is then worth \(3\), the second
alone is worth \(2\), and the two together are worth \(4\). The
timetable that is best for a union of two bundles earns from each of
them at most what that bundle is worth on its own. Every XOS
valuation is therefore subadditive, which means
\(v_i(S\cup T)\le v_i(S)+v_i(T)\) for all \(S\) and \(T\).

We measure communication on a finite domain. Each bundle value is an
integer from \(0\) to \(m^3\), in a common unit. This gives each bid a
short binary representation. Our lower bounds also hold on any larger
domain containing these XOS reports, by restricting the auction to them.
In particular, the bounds apply to unrestricted real XOS valuations.
We state communication upper bounds for the finite domain. Comparing
arbitrary real bids need not take a bounded number of bits.

For a profile \(v=(v_1,\ldots,v_n)\) let \(\OPT(v)\) be the largest
welfare \(\sum_i v_i(T_i)\) over all choices of disjoint bundles
\(T_1,\ldots,T_n\). We write \(-i\) for the set of all bidders
except \(i\) and \(v_{-i}\) for their valuations.

\paragraph{Truthful auctions.}
A deterministic auction maps every profile of reports to disjoint
bundles \(S_1,\ldots,S_n\) and payments \(\pi_1,\ldots,\pi_n\). Items
outside these bundles remain unsold. The auction is truthful on a
class of valuations if reporting her true valuation is optimal for
every bidder, whatever the others report. In symbols,
\begin{equation}\label{eq:truthful}
 v_i\bigl(S_i(v_i,v_{-i})\bigr)-\pi_i(v_i,v_{-i})
 \ \ge\ v_i\bigl(S_i(v_i',v_{-i})\bigr)-\pi_i(v_i',v_{-i})
\end{equation}
for every bidder \(i\) and all \(v_i\), \(v_i'\) and \(v_{-i}\) in the
class. Payments may have either sign, and a bidder's utility may be
negative.

A universally truthful auction is a probability distribution over
deterministic truthful auctions. The draw is independent of the
valuations. It guarantees a fraction \(\alpha\) of optimal welfare if
its expected welfare over the draw is at least \(\alpha\OPT(v)\) for
every profile \(v\). Telling the truth remains optimal for a bidder
who learns the draw before she reports. Our proof uses this property.
Once the draw is fixed, a bidder faces prices that depend only on what
the others report. An auction that is truthful only on average over
the draw need not offer such prices (Section~\ref{sec:discussion}).

\paragraph{Communication.}
We measure the communication needed to implement the allocation
on reports. Truthfulness concerns deviations to other reports.
The bidders send one bit at a time. The previous bits and the draw
determine who speaks next, and a bidder's message can depend on her
valuation and on everything said before. At the end each bidder must
know which bundle she receives. The payments need not be computed.
Dobzinski and Ron~\cite[Theorem~3.2]{dr21}
exhibit social choice rules for which computing the outcome together
with incentive-compatible payments takes exponentially more
communication than computing the outcome alone.

The \emph{communication} of an auction is the largest total number of
bits over all profiles and all draws. Computation is free.

For the second-price auction on the whole set, each bidder writes
her value in \(\ceil{\log_2(m^3+1)}\) bits. A fixed rule breaks ties.
The highest bidder wins and pays the second-highest bid. At the other
extreme, reporting every bundle value takes \(2^m\) such numbers per
bidder. Everyone can then compute an optimal allocation. Charging each
bidder the loss she imposes on the others makes this allocation rule
truthful~\cite{vic61,cla71,gro73}.

\section{From Two Bidders to Many}\label{sec:ideas}

We outline the proof for two bidders, Alice and Bob. Here the claim is
that no fixed fraction above one half is affordable. We then say what
changes with more bidders. A price list assigns prices to nonempty bundles.
Section~\ref{sec:plan} explains why we can use a short index for
such a list. For the moment, we draw fresh copies of the tests
involving Alice's name when computing her list, while retaining the
original ownership labels. Section~\ref{sec:menu} bounds the effect
of this change on the expected weights we compare.

\paragraph{The goal.}
Alice and Bob each own a set of items. The pool has about the same
expected weight as either set. We want Alice to buy at least as much
weight from the pool in expectation as she gets from her regular
items, up to a small loss. Bob faces the same comparison. They
share one pool, so their combined purchases of regular items have
about one set's weight at most. Giving both sets to their owners
realizes at least the weight of the regular items in both sets.

\paragraph{Scales and tests.}
Fix a large integer \(B\) and use \(B^2\) scales. An item of scale
\(h\) has weight \(w_h\), the base contribution of a regular item
to its owner's value. We use rapidly increasing weights. Each bidder
owns \(m/w_h\) items of this scale in expectation, so every scale
contributes the same expected weight. Each scale below the last comes with tests. At the
multiples of \(B\) we test with one name, Alice's or Bob's. At all other
scales we test with both names together. An item of Alice at scale \(r\)
has passed all tests below scale \(r\) that do not involve her name. An
item of the pool at scale \(r\) has passed all tests below scale \(r\).
Table~\ref{tab:tests} lists who can use which test.

\begin{table}[htbp]
\centering
\caption{The three kinds of tests with two bidders. The last three
columns say whether Alice's own items must pass the test at the scales
below them, whether Bob's report for the modified list uses the
original test directly, and whether Alice's plan can read it.
Ownership can still convey information about tests.}\label{tab:tests}
\medskip
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}llccl@{}}
\toprule
Names in the test & Scales & Alice's items & Direct use & Alice \\
\midrule
Alice & multiples of \(B\) & no & no & always \\
Bob & multiples of \(B\) & yes & yes & if she uses Bob's name \\
Alice and Bob & all others & no & no & if she uses Bob's name \\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{How the pool attracts Alice.}
We focus on plans that use correct names. At each scale below the
last, Alice reads one test involving her name. Before she uses Bob's
name this is her own test, and afterwards it is the joint test.
Passing the test adds \(2w_h\) to the coefficient of a nonowned
item at scale \(h\). A pool item at a higher scale has passed this
test whenever the group has the size required at \(h\).

\paragraph{Matching scales.}
We compare the average purchase rate of regular items at scale \(k\)
with that of pool items at a higher scale \(r\). A small fraction of
Alice's items at \(r\) are \emph{discounted} to base weight \(w_k\).
They provide an intermediate comparison. We first show that the
average purchase rate falls very little as we move up to \(r\)
at this same base weight. We then compare a discounted item at \(r\)
with a pool item at \(r\), changing the label of the same item while
holding the price list and all other items fixed.

If Alice uses no other name through scale \(r=k+B\), one of
\(k,\ldots,r-1\) is a multiple of \(B\). There her own test attracts
her to pool items at \(r\). Bob's test at that scale could help
her predict which of her items she gets. If this gain were large,
she could pay a small fee to use his name and improve her plan.
Near optimality limits the gain and hence the drop in average purchase
rates. At all intervening scales that test both names together, no
test of Bob alone is required for an item of Alice to move up.

Once she uses Bob's name, take \(r=k+1\) whenever \(k\) is not
a multiple of \(B\). Alice now reads the joint test at \(k\).
Passing it attracts her to the pool at \(r\), and moving up one
scale again requires no test of Bob alone.

Alice starts using Bob's name at most once. We keep only pairs in
the same interval of name use (Figure~\ref{fig:scales}). This leaves
at most \(2B\) of the \(B^2\) scales unmatched.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  every node/.style={font=\small},
  both/.style={circle,draw=otgray,line width=.6pt,minimum size=3.6mm,inner sep=0pt},
  single/.style={rectangle,draw=otgray,line width=.6pt,minimum size=3.4mm,inner sep=0pt},
  far/.style={-latex,draw=otblue,line width=.7pt},
  near/.style={-latex,draw=otteal,line width=.7pt},
  span mark/.style={draw=otgray,line width=.6pt}]
\def\dx{.92}
\foreach \h in {1,2,3}{\node[both,fill=otblue!30] (s\h) at (\h*\dx,0) {};}
\node[single,fill=otblue!30] (s4) at (4*\dx,0) {};
\foreach \h in {5,6,7}{\node[both,fill=white] (s\h) at (\h*\dx,0) {};}
\node[single,fill=white] (s8) at (8*\dx,0) {};
\foreach \h in {9,10,11,13,14,15}{\node[both,fill=otteal!30] (s\h) at (\h*\dx,0) {};}
\node[single,fill=white] (s12) at (12*\dx,0) {};
\node[both,fill=white,densely dotted] (s16) at (16*\dx,0) {};
\foreach \h in {1,...,16}{\node at (\h*\dx,-.48) {\(\h\)};}
\foreach \h/\r in {1/5,2/6,3/7,4/8}{%
  \draw[far] (s\h) to[out=62,in=118] (s\r);}
\foreach \h/\r in {9/10,10/11,11/12,13/14,14/15,15/16}{%
  \draw[near] (s\h) to[out=58,in=122] (s\r);}
\draw[span mark] (.7*\dx,-.82) -- (.7*\dx,-.94) -- (8.3*\dx,-.94) -- (8.3*\dx,-.82);
\draw[span mark] (8.7*\dx,-.82) -- (8.7*\dx,-.94) -- (16.3*\dx,-.94) -- (16.3*\dx,-.82);
\node[below] at (4.5*\dx,-.98) {Alice does not use Bob's name};
\node[below] at (12.5*\dx,-.98) {Alice uses Bob's name};
\end{tikzpicture}
\caption{Matching scales for \(B=4\) when Alice starts to use Bob's name at
scale \(9\). Squares mark the scales that test single names, circles those
that test both names together. No test is attached to the last scale. An
arrow leads from the scale of an own item to the scale of its partner in
the pool. Own items at the white scales have no partner.}\label{fig:scales}
\end{figure}

\paragraph{More bidders.}
With \(n\) bidders we use \(B^n\) scales and tests for groups of every
size. If \(B^u\) is the largest power of \(B\) that divides \(h\), then
scale \(h\) tests all groups of \(n-u\) bidders. Single names are tested
most rarely and the full group at most scales. A bidder who uses \(q\)
names reads the test of a group of \(q+1\) bidders, herself included. We
try to match \(k\) with \(k+B^{n-q-1}\). The matching in
Section~\ref{sec:matching} discards pairs that cross a change in
the names used or a test of too small a group. The fraction discarded
tends to zero with \(1/B\) for fixed \(n\).

\paragraph{Wrong names.}
Alice does not know which of the names on her list is Bob's. Her
valuation takes the best timetable over all of them. Could the menu make
a wrong name attractive to her? At each scale Alice uses a
\emph{tail}, the part of a name starting at that scale.
Tests indexed by a wrong tail are noise. A list could still favor plans that exploit an
accidental correlation with that noise. Lemma~\ref{lem:wrong}
shows that a small set of wrong tails meets all such plans and
that Alice is unlikely to hold any of those tails.

\section{The Main Theorem}\label{sec:main}

Selling all items as one bundle guarantees a fraction \(1/n\) of
optimal welfare. The theorem says that any fixed improvement takes
exponentially many bits.

\begin{theorem}[Main Theorem]\label{thm:main}
Fix \(n\ge2\) and \(\varepsilon>0\). There is a number \(\gamma>0\)
such that the following holds for all sufficiently large \(m\). If a
universally truthful auction for \(n\) bidders with XOS valuations
over \(m\) items has expected welfare at least
\((1/n+\varepsilon)\OPT(v)\) on every profile \(v\), then computing its
allocation takes more than \(2^{\gamma m}\) bits in the worst case.
\end{theorem}

The fraction \(1/n\) itself is cheap. Since
\(\OPT(v)\le\sum_i v_i(M)\le n\max_i v_i(M)\), the second-price auction
for the whole set \(M\) attains it with \(O(n\log(m+1))\) bits. For three
bidders a third costs \(O(\log(m+1))\) bits. A guarantee of \(34\%\)
costs more than \(2^{\gamma m}\) bits for large \(m\).

The inputs that defeat the auctions come from a single distribution.

\begin{proposition}[One distribution for all auctions]\label{prop:distribution}
Fix \(n\ge2\) and \(\varepsilon>0\). There is a number \(\gamma>0\)
such that for all sufficiently large \(m\) there is a distribution
over profiles \(v\) of XOS valuations, with integer values of
\(O(\log m)\) bits, on which every deterministic truthful auction for
XOS valuations with communication at most \(2^{\gamma m}\) has
expected welfare less than \((1/n+\varepsilon)\,\E\OPT(v)\).
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We average over the distribution in Proposition~\ref{prop:distribution}.
If an auction costs at most \(2^{\gamma m}\) bits, the proposition
applies for every draw. Integrating its strict inequality over the
independent draw rules out the proposed guarantee on all profiles,
since
\[
 \E_{v,\mathrm{draw}}\sum_i v_i(S_i)
 < (1/n+\varepsilon)\E_v\OPT(v).\qedhere
\]
\end{proof}

\begin{corollary}\label{cor:constant}
Let \(\alpha>0\).
\begin{enumerate}
\item[(i)] No universally truthful auction with communication
polynomial in \(n\) and \(m\) guarantees a fraction \(\alpha\) of
optimal welfare for all \(n\) and \(m\).
\item[(ii)] No deterministic truthful auction with communication
polynomial in \(m\) guarantees half of optimal welfare for three
bidders.
\end{enumerate}
Both statements hold for XOS and for subadditive valuations.
\end{corollary}

\begin{proof}
For~(i) we take a fixed \(n\ge 2\) with \(n>1/\alpha\) and apply
Theorem~\ref{thm:main} with \(\varepsilon=\alpha-1/n\). For~(ii) take
\(n=3\) and \(\varepsilon=1/6\). We restrict a subadditive auction to XOS reports.
This preserves truthfulness and welfare guarantees without increasing communication.
\end{proof}

\subsection{How we prove it}\label{sec:plan}

Fix the other bidders' reports. Truthfulness gives bidder \(i\) a
price for each bundle she can obtain. We call these payments her
\emph{menu}. Communication for the allocation alone need not bound
the number of menus. A payment independent of her report could contain
any information about the other bidders. For our integer inputs we
can replace the menu by one of a few \emph{price lists}. The list
only has to support the bidder's choice when she gets a nonempty bundle.

\begin{lemma}[Few price lists]\label{lem:menus}
Let \(H\) be a positive integer with \((m+1)(H+1)\le m^3\). Consider a deterministic auction that
is truthful on XOS valuations and has communication \(C\). For each
bidder \(i\) there is a collection of at most \(2^{C+m}\) price lists,
each assigning an integer \(p(S)\) to every nonempty bundle \(S\), such
that the others' reports select one list \(p\) from the collection with
the following property. Whenever \(v_i\) is an XOS valuation with
integer values at most \(H\) and bidder \(i\) receives a nonempty
bundle, this bundle maximizes \(v_i(S)-p(S)\) over all nonempty
bundles \(S\).
\end{lemma}

Dobzinski~\cite[Theorem~2.3]{dob16} bounds the number of menus
when communication includes payments. Ron et al.~\cite[Theorem~5.7]{rtwz24}
state this bound for report domains containing all XOS valuations.
To count auxiliary price lists using allocation messages alone,
we adapt Dobzinski's idea of reporting prices as a valuation.
In Appendix~\ref{app:menus} we show that the
messages and the bidder's own bundle identify the auxiliary list.

We fix one such selection for each bidder. For the hard
inputs in Section~\ref{sec:inputs}, we show that a bidder who buys at
the prices of such a list gets at least as much expected weight
from a common pool as from her regular items, up to a small loss. Section~\ref{sec:fixed} proves this for lists that
use fresh copies of the tests involving this bidder, keeping
ownership fixed. Section~\ref{sec:menu} bounds the change in the joint
law of the list and the data used to evaluate her choices.

\section{The Hard Inputs}\label{sec:inputs}

We now define the distribution of Proposition~\ref{prop:distribution}.
Every bidder owns a set of items, and the items in the pool belong to
nobody. We first describe who owns what, then what the items are worth,
and finally how to choose the constants. Table~\ref{tab:notation} at the
end of the section collects the notation.

\subsection{Scales, names, and tests}

An item of scale \(r\) has \emph{weight} \(w_r\).
Its frequency is proportional to \(1/w_r\). We use weights to count
items. The owner's value for a bundle also depends on her plan. The weights
\(w_1<\cdots<w_R\) are integers. At each scale \(h<R\) we test groups of
\(d_h\) bidders. For Theorem~\ref{thm:main} we fix a rational number
\(0<\delta<\min\{1/20,\varepsilon/5\}\) and an integer
\(B\ge2n/\delta\), and set
\begin{equation}\label{eq:scales}
 R=B^n,\qquad
 d_h=n-u\ \text{ if \(B^u\) is the largest power of \(B\) dividing \(h\).}
\end{equation}

\paragraph{Names.}
The name of bidder \(j\) is a string of \(R-1\) independent symbols. The
\(h\)-th symbol is uniform among \(\ceil{e^{c_hm}}\) symbols, for a small
constant \(c_h>0\). At scale \(h\) we use only the \emph{tail} of the
name, which consists of the symbols at positions \(h,\ldots,R-1\). For
each symbol of \(j\)'s name every other bidder holds a list. It contains
the true symbol and each other symbol independently with probability
\(e^{-\kappa m}\), where \(\kappa>0\) is smaller than every \(c_h\). A
string of symbols from the lists of bidder \(i\) is a \emph{candidate}
for the corresponding tail of \(j\). The lists are exponentially long,
and they do not show which candidate is right.

\paragraph{Tests.}
Consider a scale \(h<R\), a nonempty group \(J\subseteq N\), an
assignment \(\tau\) of a tail from position \(h\) on to each member of
\(J\), and an item \(x\). For every such choice we draw an independent
bit \(T_{J,h}(\tau,x)\) that equals one with probability \(\eta_h\). At
the true tails of the members we call this bit the test
\(X_{J,h}(x)\) of the group \(J\). Item \(x\) passes the test if the bit
is one. Without the names of all members of \(J\) nobody can tell which
of the bits \(T_{J,h}(\cdot,x)\) is the test.

Ownership depends on the tests of groups of exactly \(d_h\) bidders. For
\(G\subseteq N\) and \(r\le R\) let
\begin{equation}\label{eq:pass}
 Z_{G,r}(x)=\prod_{h<r}\ \prod_{J\subseteq G,\,|J|=d_h}X_{J,h}(x),
 \qquad \theta_{G,r}=\E Z_{G,r}(x).
\end{equation}
Thus \(Z_{G,r}(x)=1\) if \(x\) passes these tests for all groups within
\(G\) at all scales below \(r\).

\subsection{Who owns what}

Given the names and the bits, every item independently receives at most
one label. For each bidder \(i\) and all \(1\le k\le r\le R\) the label
\((i,r,k)\) has probability
\begin{equation}\label{eq:labels}
 \frac{\rho_{rk}}{w_r}\,\frac{Z_{-i,r}(x)}{\theta_{-i,r}},
 \qquad\text{and the label ``pool at scale \(r\)'' has probability}\quad
 \frac1{w_r}\,\frac{Z_{N,r}(x)}{\theta_{N,r}} .
\end{equation}
An item with label \((i,r,k)\) belongs to bidder \(i\), has scale \(r\),
and has base weight \(w_k\) in her score. We set \(\rho_{11}=1\), and for
\(r\ge2\) we set \(\rho_{rr}=1-\delta\) and \(\rho_{rk}=\delta/(r-1)\) for
\(k<r\). So most of her items at scale \(r\) have base weight \(w_r\).
The others have \(k<r\), and we call them \emph{discounted}.

An item of bidder \(i\) at scale \(r\) has passed the tests of all groups
without \(i\) below scale \(r\). An item of the pool at scale \(r\) has
passed the tests of all groups. Averaged over the bits, the label
\((i,r,k)\) has probability \(\rho_{rk}/w_r\).

For a bundle \(S\) let \(\own_i(S)\) be the total weight of the items in
\(S\) that belong to \(i\) and are not discounted, and let \(\pool(S)\)
be the total weight of the items in \(S\) that belong to the pool. Each
scale contributes about \(m\) to both, and
\begin{equation}\label{eq:totals}
 (1-\delta)Rm\le\E\own_i(M)\le Rm,\qquad \E\pool(M)=Rm .
\end{equation}

\subsection{What the items are worth}

Bidder \(i\)'s value for a bundle is its best score over many plans. A
\emph{plan} corresponds to a timetable in the introduction. It decides
which names to use and predicts which of her items she will receive. For
the predictions she holds private integers \(\xi_{ih}(x)\), which are
independent and uniform on \(\{1,\ldots,K_h\}\).

A plan \(s\) of bidder \(i\) consists of two parts.
\begin{enumerate}
\item[(i)] \emph{Names.} There are sets
\(I_1\subseteq\cdots\subseteq I_{R-1}\subseteq N\setminus\{i\}\). At
scale \(h\) the plan uses the names of the bidders in \(I_h\). When
bidder \(j\) enters at scale \(h\), the plan fixes a candidate for \(j\)'s
tail from position \(h\) on. At later scales it uses the remaining part
of this string.
\item[(ii)] \emph{Predictions.} For all \(k\le h<R\) there is a rule that
assigns to every item \(x\) with label \((i,h,k)\) a prediction
\(a_s(x)\in\{0,l_h,2l_h,\ldots,1\}\). The prediction is a function of
\(\xi_{ih}(x)\) and of the bits \(T_{J,h}(\cdot,x)\) of the nonempty
groups \(J\subseteq I_h\) at the tails in the plan. The function is the
same for all items with this label.
\end{enumerate}
The plan is \emph{true} if all its tails are the true ones.

For a nonempty bundle \(S\) let
\begin{align}
 \score_s(S)={}&m-m\sum_{h<R}l_h\,|I_h\setminus I_{h-1}|\notag\\
 &+\sum_{x\text{ has label }(i,h,k)}
   w_k\Bigl[b_h\ind_{\{x\in S\}}
   +\eta_h\Bigl(a_s(x)\ind_{\{x\in S\}}-\tfrac12a_s(x)^2\Bigr)\Bigr]
   \label{eq:score}\\
 &+\sum_{x\in S\text{ is not owned by }i}\ \sum_{h<R}2w_h\,\chi_{s,h}(x).
 \notag
\end{align}
Here \(I_0=\emptyset\), \(b_h=1+2\sum_{g<h}\eta_g\), and
\(\chi_{s,h}(x)=T_{I_h\cup\{i\},h}(\cdot,x)\) at bidder \(i\)'s own tail
and the tails in the plan. At the last scale there is no prediction.
We set \(\eta_R=0\) and \(a_s(x)=0\) for items owned at that scale. The valuation is \(v_i(\emptyset)=0\) and
\begin{equation}\label{eq:value}
 v_i(S)=\max_s\score_s(S)\qquad\text{for }S\neq\emptyset .
\end{equation}

The first line of~\eqref{eq:score} is a constant less a \emph{fee} of
\(l_hm\) for each name that the plan starts to use at scale \(h\). The
second line concerns her own items. An item with label \((i,h,k)\) adds
\(w_k\) if she receives it, up to the factor \(b_h\), which is close to
one and rises slightly with the scale. The other term rewards
predictions. If she receives \(x\) with probability \(f\), then its
expectation \(w_k\eta_h(af-a^2/2)\) is largest at the prediction
\(a=f\). The last line concerns all other items. At each scale she reads
the test of the group \(I_h\cup\{i\}\), and an item that passes adds
\(2w_h\). This is how the pool attracts her. The valuations do not say
which items are in the pool.

\subsection{How to choose the constants}\label{sec:constants}

Let \(Q_h=\eta_h^{\binom{n-1}{d_h}}\) be the probability that an item
passes the tests at scale \(h\) of all groups of \(d_h\) bidders without
\(i\). We require, for all \(k\le h<R\) and with \(c_0=1\),
\begin{align}
 &\eta_h\le\delta2^{-h-2},\qquad
  nl_h+6w_h\eta_h\le\frac{2^{-h}}{100}\min\{1,l_1,\ldots,l_{h-1}\},
  \label{eq:small}\\
 &\frac{w_h}{\rho_{hk}Q_h}\sqrt{l_h^2+\frac{2nl_h}{\eta_hw_k}}
  \le\frac{\delta}{2R},\label{eq:fee}\\
 &K_h\ge\frac{100w_h}{l_h^2},\qquad
  c_h\le\min\Bigl\{\frac{c_{h-1}}2,\ \frac{l_h^2}{10^6nw_h^2}\Bigr\},
  \label{eq:names}\\
 &w_{h+1}\ge2w_h,\qquad
  \frac{n+1}{w_{h+1}\theta_{N,h+1}}\le\frac{2^{-h-1}c_h}{64}.
  \label{eq:rare}
\end{align}
By~\eqref{eq:small}, everything that happens above scale \(h\) matters
less than a single fee at scale \(h\). By~\eqref{eq:fee}, fees are so
small that a bidder uses every name that would improve her predictions
noticeably. Condition~\eqref{eq:names} keeps the number of names at scale
\(h\) small compared with the exponential rate at which averages over
items concentrate. Condition~\eqref{eq:rare} makes the items of higher
scales so rare that they reveal little about the tests of scale \(h\).

We start with \(w_1\ge8(n+1)\) and choose \(\eta_h,l_h,K_h,c_h,w_{h+1}\)
in this order for \(h=1,\ldots,R-1\). Each requirement asks the next
constant to be small enough or large enough. We take \(\eta_h\) rational
and \(1/l_h\) an integer. Condition~\eqref{eq:fee} implies
\(l_h<\eta_h\), and by the bound on \(w_1\) and~\eqref{eq:rare} the probabilities
in~\eqref{eq:labels} add up to at most \(1/4\) for each item. We then
set
\[
 \kappa=\frac{c_{R-1}}{4n},\qquad \gamma=\frac\kappa4,
\]
and take \(t>0\) with \(100\,tw_R\le l_h\) for all \(h<R\). For fixed
\(n\) and \(\varepsilon\) none of these constants depends on \(m\), and
the symbols \(o(\cdot)\) refer to \(m\to\infty\).

\subsection{What we need from the inputs}\label{sec:need}

The first lemma says that the values are as described. Part~(b) will let
us ignore everything above a given scale.

\begin{lemma}[The inputs]\label{lem:inputs}
\begin{enumerate}
\item[(a)] Every \(v_i\) is XOS. An integer that does not depend on \(m\)
turns all values into integers when we multiply by it, and all values are
\(O(m)\).
\item[(b)] With probability \(1-o(1)\) the following holds for every
bidder, every plan, every bundle, and every \(h<R\). The terms
of~\eqref{eq:score} that come from fees, predictions, and items not owned
by the bidder at scales above \(h\) add up to at most \(l_hm/100\) in
absolute value. At all scales together they add up to at most \(m/100\).
\item[(c)] \(\E\OPT(v)\ge(1-\delta)nRm\).
\end{enumerate}
\end{lemma}

The tests and the labels depend on each other. When we study the tests of
scale \(h\), we therefore compare the true distribution with a simpler
one. In the \emph{reference law} \(P_h\), items of scale \(r>h\) are given
to bidder \(i\) without regard to the tests. For \(r>h\) the label
\((i,r,k)\) has probability \(\rho_{rk}/(w_r\theta_{N,r})\). Names, lists,
bits, private integers, and the labels \((i,r,k)\) with \(r\le h\) follow
the same rules as before. We do not define a pool under \(P_h\).

\begin{lemma}[Reference law]\label{lem:reference}
Under \(P_h\) the bits at the scales \(h,\ldots,R-1\) are independent of
the ownership labels, including both indices of each label. The true distribution of
names, lists, bits, private integers, and owned items has a density of at
most \(e^{c_hm/32}\) with respect to \(P_h\). This density depends only on
the tests and the labels.
\end{lemma}

We prove both lemmas in \hyperref[app:inputs]{Appendix~\ref*{app:inputs}}.
Write \(D\) for a common denominator of the coefficients in
\eqref{eq:score}. By the proof of Lemma~\ref{lem:inputs}(a), the
integer reports \(Dv_i\) have height at most \(H=D(1+4w_R)m\),
even if we replace test bits and keep all labels fixed. For fixed
\(n,\varepsilon\) we have \((m+1)(H+1)\le m^3\) for all large \(m\).
This leaves room for the reports used to count price lists.

\begin{proposition}[Own items and the pool]\label{prop:key}
Consider a deterministic truthful auction for XOS valuations with
communication at most \(2^{\gamma m}\). Let \(S_i\) be bidder \(i\)'s
bundle when the bidders submit \(Dv\). Then
\[
 \E\bigl[\own_i(S_i)-\pool(S_i)\bigr]\le\delta Rm+o(m)
 \qquad\text{for every bidder }i.
\]
\end{proposition}

A bidder thus gets hardly more from her own set than from the pool. We
now show that this is enough.

\begin{proof}[Proof of Proposition~\ref{prop:distribution}]
We use the reports and bundles of Proposition~\ref{prop:key}. Welfare and the optimum
both scale by \(D\), so we measure them in the original units.
In particular the distribution in the proposition is the law of \(Dv\).

If \(x\) has label \((i,h,k)\), it adds at most \((1+\delta)w_k\) to the
score of a bundle by~\eqref{eq:small}. The sum of the base weights of bidder
\(i\)'s discounted items is at most \(\sum_{r\ge2}\delta w_{r-1}m/w_r\le\delta Rm/2\)
in expectation. With Lemma~\ref{lem:inputs}(b) this gives
\[
 \E v_i(S_i)\le(1+\delta)\bigl(\E\own_i(S_i)+\tfrac12\delta Rm\bigr)
 +2m+o(m).
\]
The bundles are disjoint, so \(\sum_i\pool(S_i)\le\pool(M)\).
Proposition~\ref{prop:key} and~\eqref{eq:totals} then bound the expected
welfare by
\[
 \E\sum_iv_i(S_i)\le(1+\delta)\bigl(1+\tfrac32\delta n\bigr)Rm+2nm+o(m).
\]
We divide by the bound in Lemma~\ref{lem:inputs}(c). Since
\(R\ge B\ge2n/\delta\) and \(\delta<1/20\),
\[
 \frac{\E\sum_iv_i(S_i)}{\E\OPT(v)}
 \le\frac{1+\delta}{1-\delta}\Bigl(\frac1n+\frac32\delta\Bigr)
   +\frac{2}{(1-\delta)R}+o(1)
 \le\frac1n+4\delta+o(1)<\frac1n+\varepsilon
\]
for all large \(m\).
\end{proof}

\begin{table}[htbp]
\centering
\caption{Notation. The last column gives the place of the
definition.}\label{tab:notation}
\medskip
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lp{.62\linewidth}l@{}}
\toprule
Symbol & Meaning & Defined in \\
\midrule
\(M,N,m,n\) & items, bidders, and their numbers & Section~\ref{sec:model} \\
\(v_i,\ \OPT(v)\) & valuation of bidder \(i\), optimal welfare & Section~\ref{sec:model} \\
\(D,\ H\) & denominator and bound on integer reports & Section~\ref{sec:need} \\
\(C,\ p\) & communication, price list & Lemma~\ref{lem:menus} \\
\addlinespace
\(R,\ w_r\) & number of scales, weight of an item of scale \(r\) & \eqref{eq:scales} \\
\(\delta,\ \rho_{rk}\) & discount rate, share with base weight \(w_k\) at scale \(r\) & \eqref{eq:labels} \\
\(d_h,\ \eta_h\) & size of the groups tested at scale \(h\), probability of passing a test & Section~\ref{sec:inputs} \\
\(c_h,\ \kappa\) & exponents for the number of symbols and for the lists & Section~\ref{sec:inputs} \\
\(X_{J,h}(x)\) & test of group \(J\) at scale \(h\) & Section~\ref{sec:inputs} \\
\(Z_{G,r}(x),\ \theta_{G,r}\) & whether \(x\) passes all tests within \(G\) below scale \(r\), its mean & \eqref{eq:pass} \\
\(Q_h\) & probability of passing all tests without \(i\) at scale \(h\) & Section~\ref{sec:constants} \\
\((i,r,k)\) & label of an item of \(i\) with scale \(r\) and base weight \(w_k\) & \eqref{eq:labels} \\
\(\own_i,\ \pool\) & regular weight of \(i\), pool weight & \eqref{eq:totals} \\
\addlinespace
\(s,\ I_h,\ a_s(x)\) & plan, names it uses at scale \(h\), prediction for item \(x\) & Section~\ref{sec:inputs} \\
\(\xi_{ih}(x),\ K_h\) & private integer, its range & Section~\ref{sec:inputs} \\
\(l_h,\ b_h,\ \chi_{s,h}(x)\) & grid spacing, base multiplier, test read by \(s\) & \eqref{eq:score} \\
\(ml_h\) & fee for each name first used at scale \(h\) & \eqref{eq:score} \\
\(P_h\) & reference law for scale \(h\) & Section~\ref{sec:need} \\
\addlinespace
\(\lambda,\ \Psi\) & pool multiplier, difference in weights & Section~\ref{sec:oneplan} \\
\(t,\ A_s\) & size of the perturbation, best bundle under plan \(s\) & \eqref{eq:perturbed} \\
\(\mathcal E,\ q_r(x)\) & what the prices may depend on, chance of the pool label & \eqref{eq:alike} \\
\(\beta_h(k)\) & how often \(i\) gets an item with label \((i,h,k)\) & \eqref{eq:beta} \\
\bottomrule
\end{tabular*}
\end{table}

\section{Prices That Ignore a Bidder's Name}\label{sec:fixed}

Fix a bidder \(i\). We call the bits \(T_{J,h}(\cdot,x)\) of the groups
\(J\) that contain \(i\) the \emph{bits of \(i\)}. The reports of the
others depend on them, because the plans of the others read tests of
groups with \(i\). We change which tests the opponents use in their plans. Replace all bits of
\(i\) by an independent copy, leave everything else unchanged, including
who owns which items, and let the others report the valuations that
result. Let \(p\) be the price list of Lemma~\ref{lem:menus} for the resulting
reports, converted back to score units. In detail, we submit the
reports multiplied by \(D\), use the height \(H\) from
Section~\ref{sec:need}, and divide prices by \(D\). The replacement leaves the information in the ownership labels
intact. Section~\ref{sec:menu} shows that the true reports of
the others lead to almost the same result.

Let \(\mathcal E\) collect all names, the lists and private integers of
the others, the bits of all groups without \(i\), the labels of all items
owned by others, and the independent copy. It determines \(p\). In this
section we consider only true plans of bidder \(i\), so her lists do not
matter. What remains is, for each item \(x\), the bits of \(i\) for
\(x\), her private integers, and the label of \(x\) if no other bidder
owns it. Given \(\mathcal E\) these data are independent across items.

How do her own items differ from the pool, given \(\mathcal E\)? They do
not. Let \(\nu(x)\) be the probability that no other bidder owns \(x\),
given the names and the bits of the groups without \(i\). It is at least
\(3/4\). If no other bidder owns \(x\), then
\begin{equation}\label{eq:alike}
\begin{aligned}
 \Pr[x\text{ has label }(i,r,k)\mid\mathcal E]&=\rho_{rk}\,q_r(x),\\
 \Pr[x\text{ is in the pool at scale }r\mid\mathcal E]&=q_r(x),
\end{aligned}
 \qquad q_r(x)=\frac{Z_{-i,r}(x)}{\nu(x)\,w_r\,\theta_{-i,r}} .
\end{equation}
The first line follows from~\eqref{eq:labels}, since \(\mathcal E\)
determines \(Z_{-i,r}(x)\). An item of the pool must also pass the tests
of the groups with \(i\). Given the names and the other bits this happens
with probability \(\theta_{N,r}/\theta_{-i,r}\), which cancels against the
normalization in~\eqref{eq:labels}. In both lines we divide by \(\nu(x)\)
because no other bidder owns \(x\). We set \(q_r(x)=0\) if another bidder
owns \(x\). At every scale the pool label is thus exactly as likely as all
labels of \(i\) together.

\subsection{One plan at a time}\label{sec:oneplan}

How much more does bidder \(i\) get from her own set than from the pool?
We add a small reward for the difference in weights. We count
the pool once in the fixed-\(n\) argument and twice in
Section~\ref{sec:growth}. To cover both cases, fix
\(\lambda\in\{1,2\}\) and write
\(\Psi(S)=\own_i(S)-\lambda\pool(S)\). For a true plan \(s\) and
\(u\in\{0,t\}\) let
\begin{equation}\label{eq:perturbed}
 U_s(u)=\max_{S\neq\emptyset}\bigl\{\score_s(S)-p(S)
   +u\Psi(S)\bigr\},
\end{equation}
and let \(A_s\) be a maximizer for \(u=t\), with ties broken in a fixed
order. There are finitely many true plans, and their number does not
depend on \(m\). We call \(s\) \emph{nearly optimal} if
\begin{equation}\label{eq:near}
 \E[U_{s'}(0)\mid\mathcal E]\le\E[U_s(0)\mid\mathcal E]+m^{3/4}
 \qquad\text{for every true plan }s'.
\end{equation}

\begin{lemma}[One plan at a time]\label{lem:plan}
With probability \(1-o(1)\) the following holds for every bundle \(S\)
that maximizes \(v_i-p\) over the nonempty bundles and every true plan
\(s\) with \(\score_s(S)=v_i(S)\). The plan \(s\) is nearly optimal, and
\[
 \Psi(S)\le\E[\Psi(A_s)\mid\mathcal E]+2m^{2/3}/t.
\]
\end{lemma}

\begin{proof}
Given \(\mathcal E\), each \(U_s(u)\) is a function of independent data,
one block per item, and changing one block moves it by at most
\(O(w_R)\). By \technique{McDiarmid's inequality} all \(U_s(u)\) are
within \(m^{2/3}\) of their conditional expectations with probability
\(1-o(1)\). Since \(v_i\ge\score_{s'}\) for every true plan \(s'\) and
\(\score_s(S)=v_i(S)\), we have
\(U_s(0)=\max_{S'\neq\emptyset}(v_i(S')-p(S'))\ge U_{s'}(0)\). Hence
\(s\) is nearly optimal since \(2m^{2/3}\le m^{3/4}\) for large \(m\).
Moreover \(S\) attains \(U_s(0)\), while
\(A_s\) attains \(U_s(t)\), so
\[
  t\Psi(S)\le U_s(t)-U_s(0)
 \le t\Psi(A_s).
\]
We average the second inequality with \(s\) fixed. On the common
concentration event the first gives
\[
 t\Psi(S)\le \E[U_s(t)-U_s(0)\mid\mathcal E]+2m^{2/3}
 \le t\E[\Psi(A_s)\mid\mathcal E]+2m^{2/3}.\qedhere
\]
\end{proof}

It remains to bound the expectation in Lemma~\ref{lem:plan} for a nearly
optimal true plan. We fix such a plan \(s\) with name sets \(I_h\). All
statements below hold for \(\mathcal E\) outside an event of probability
\(o(1)\). For \(k\le h\le R\) let
\begin{equation}\label{eq:beta}
 \beta_h(k)=\frac{w_h}{\rho_{hk}m}\sum_x
 \Pr\bigl[x\text{ has label }(i,h,k)\text{ and }x\in A_s\mid\mathcal E\bigr].
\end{equation}
This is the expected count she receives, normalized by the
unconditional expected count. Given the names, the quantities
\(w_hq_h(x)\) are independent across items, bounded by
\(2/\theta_{-i,h}\), and have mean one by~\eqref{eq:alike}.
Hoeffding's inequality gives
\(\bigl|m^{-1}\sum_xw_hq_h(x)-1\bigr|\le m^{-1/3}\) with high
probability, so \(\beta_h(k)\le1+o(1)\). The expected weight she gets from her own set is
\begin{equation}\label{eq:ownsum}
 \E[\own_i(A_s)\mid\mathcal E]=m\sum_{k=1}^R\rho_{kk}\beta_k(k)
 \le m\sum_{k=1}^R\beta_k(k).
\end{equation}

\subsection{Moving up one scale}\label{sec:up}

Her items of worth \(w_k\) appear at all scales from \(k\) on. We compare
two neighboring scales \(h\) and \(h+1\). An item that moves from \(h\)
to \(h+1\) has passed the tests of all groups of \(d_h\) other bidders,
and the menu can see this. A plan with fewer than \(d_h\)
names cannot use these tests for prediction. If they changed the
average purchase rate substantially, the bidder could improve her
predictions enough to pay for all the missing names.

\begin{lemma}[One scale up]\label{lem:up}
Let \(s\) be a nearly optimal true plan and let \(k\le h<R\). If
\(|I_h|<d_h\), then \(\beta_{h+1}(k)\ge\beta_h(k)-\delta/R\).
\end{lemma}

\begin{proof}
Let \(L_x\) be the event that \(x\) has label \((i,h,k)\). The
\emph{record} \(z_x\) consists of \(\xi_{ih}(x)\) and the tests
\(X_{J,h}(x)\) of all nonempty groups \(J\subseteq N\setminus\{i\}\). As
\(s\) is true, the prediction \(a_s(x)\) is a function of the record that
uses only groups \(J\subseteq I_h\). For a record \(z\) let
\[
 f(z)=\frac{\sum_x\Pr[L_x,\ z_x=z,\ x\in A_s\mid\mathcal E]}
           {\sum_x\Pr[L_x,\ z_x=z\mid\mathcal E]}
\]
be the average chance of getting an item with label \((i,h,k)\) and
record \(z\). We set \(f(z)=0\) when its denominator vanishes.
On environments outside the support of the true law we set the whole
rule to zero. We can thus use the same function of \(\mathcal E\)
under the reference law.

Steps 1--3 bound the gain from seeing more tests. Steps 4 and 5
use that bound to compare purchase rates at neighboring scales.

\proofstep{The gain from a better forecast}
We claim that
\begin{equation}\label{eq:accurate}
 \frac1m\sum_x\E\bigl[\ind_{L_x}(a_s(x)-f(z_x))^2\mid\mathcal E\bigr]
 \le l_h^2+\frac{2nl_h}{\eta_hw_k}.
\end{equation}
Let \(\bar f\) be \(f\) rounded to the nearest multiple of \(l_h\). Let
\(s''\) arise from \(s\) when we predict \(\bar f(z_x)\) for the items
with label \((i,h,k)\) and change nothing else. This need not be a plan,
since \(\bar f\) may read tests of names outside \(I_h\), but its score
and \(U_{s''}\) are defined as before. We evaluate \(s''\) at the bundle
\(A_s\). By the definition of \(f\),
\begin{align}
 \E[U_{s''}(t)-U_s(t)\mid\mathcal E]
 &\ge w_k\eta_h\sum_x\E\Bigl[\ind_{L_x}\Bigl((\bar f-a_s)f
   -\tfrac12(\bar f^2-a_s^2)\Bigr)\,\Big|\,\mathcal E\Bigr]\notag\\
 &=\tfrac12w_k\eta_h\sum_x\E\bigl[\ind_{L_x}
   \bigl((a_s-f)^2-(\bar f-f)^2\bigr)\mid\mathcal E\bigr],
   \label{eq:gain}
\end{align}
where \(a_s\) is taken at \(x\), and \(f\) and \(\bar f\) at \(z_x\).

\proofstep{The cost of the extra names}
We compare \(s''\) with a feasible plan \(s'\). From scale \(h\)
on, \(s'\) uses all other bidders' true names and the predictions
of \(s''\), ignoring any extra arguments. It pays at most
\((n-1)l_hm\) in extra fees at \(h\). Above \(h\) the terms that
can change differ by at most \(2l_hm/100\) on the event of
Lemma~\ref{lem:inputs}(b).

At \(h\) the remaining change replaces the test for
\(I_h\cup\{i\}\) by the test for \(N\) on items that \(i\) does
not own. To compare the two versions of \(U_{s''}(0)\) under \(P_h\),
we fix all data except the original bits of \(i\) at \(h\).
There are no pool labels in this experiment. Neither version uses
them at \(u=0\). The conditioning fixes \(\mathcal E\), hence also
the price list and the replacement rule. In either version these
tests are independent Bernoulli variables of mean \(\eta_h\).
The maxima therefore have equal conditional means. Changing one
test costs at most \(2w_h\). By McDiarmid's inequality, the probability
that the maxima differ by more than \(l_hm/100\) is at most
\[
 4\exp\bigl(-l_h^2m/(8\cdot10^4w_h^2)\bigr).
\]
We integrate before multiplying by the density bound
\(e^{c_hm/32}\) of Lemma~\ref{lem:reference}.

\proofstep{From joint probability to conditional expectation}
We take the union over \(h,k\), the true plans and the possible
replacement rules, and include failures of Lemma~\ref{lem:inputs}(b).
For fixed parameters this union has probability at most \(e^{-a m}\)
for some \(a>0\), by~\eqref{eq:names} and the proof of that lemma.
By Markov's inequality its conditional probability given \(\mathcal E\)
is at most \(e^{-a m/2}\) except on a set of environments of probability
at most \(e^{-a m/2}\). On the exceptional outcomes, two maxima at
the same prices differ by at most the largest pointwise score
difference, bounded by \(10w_Rm\). This uniform comparison permits
the choice of \(s\) and its rule after observing \(\mathcal E\).

Each perturbation costs at most \(2tw_Rm\). Using near optimality
for \(s'\) at zero, we get
\begin{align*}
 \E[U_{s''}(t)-U_s(t)\mid\mathcal E]
 &\le (n-1)l_hm+3l_hm/100+4tw_Rm\\
 &\quad +m^{3/4}+10w_Rm e^{-a m/2}
 \ \le\ nl_hm .
\end{align*}
Together with~\eqref{eq:gain} and \(|\bar f-f|\le l_h/2\) this
gives~\eqref{eq:accurate}.

\proofstep{Reweighting by the tests}
Let \(\varphi(x)\) be the product of the tests \(X_{J,h}(x)\) over all
\(J\subseteq N\setminus\{i\}\) with \(|J|=d_h\). It has mean \(Q_h\). We
claim that
\begin{equation}\label{eq:shift}
 \frac{w_h}{\rho_{hk}m}\sum_x
 \E\Bigl[\ind_{L_x}\ind_{\{x\in A_s\}}\frac{\varphi(x)}{Q_h}
   \,\Big|\,\mathcal E\Bigr]
 \ge\beta_h(k)-\frac{\delta}{2R}-o(1).
\end{equation}
The groups in \(\varphi\) have more than \(|I_h|\) members, so \(a_s(x)\)
does not use their tests. The label \((i,h,k)\) depends only on tests
below scale \(h\). Before we condition on \(\mathcal E\), the variable
\(\ind_{L_x}a_s(x)(\varphi(x)/Q_h-1)\) therefore has mean zero. For a fixed rule its conditional expectation given \(\mathcal E\)
is the conditional label probability in~\eqref{eq:alike} times
the private-integer average of \(a_s(x)\) times
\(\varphi(x)/Q_h-1\). Given the names these products are independent
across items, centered and bounded by \(1/Q_h\). Hoeffding's
inequality and a union bound over all true rules bound their
average in absolute value by \(m^{-1/3}\) with high probability. As \(\varphi(x)\) is a function of the record, we may replace
\(\ind_{\{x\in A_s\}}\) by \(f(z_x)\) in the following sum, and
\begin{align*}
 \frac1m\Bigl|\sum_x\E\Bigl[\ind_{L_x}\ind_{\{x\in A_s\}}
   \Bigl(\frac{\varphi(x)}{Q_h}-1\Bigr)\Big|\mathcal E\Bigr]\Bigr|
 &\le\frac1{Q_hm}\sum_x\E\bigl[\ind_{L_x}|f(z_x)-a_s(x)|\mid\mathcal E\bigr]
   +o(1)\\
 &\le\frac1{Q_h}\sqrt{l_h^2+\frac{2nl_h}{\eta_hw_k}}+o(1)
\end{align*}
by~\eqref{eq:accurate} and \technique{Cauchy--Schwarz}. We multiply by
\(w_h/\rho_{hk}\) and use~\eqref{eq:fee}.

\proofstep{Moving the same item up one scale}
Since \(Z_{-i,h+1}=Z_{-i,h}\varphi\) and
\(\theta_{-i,h+1}=\theta_{-i,h}Q_h\), formula~\eqref{eq:alike} gives
\[
 \frac{w_{h+1}}{\rho_{h+1,k}}\Pr[x\text{ has label }(i,h+1,k)\mid\mathcal E]
 =\frac{w_h}{\rho_{hk}}\Pr[L_x\mid\mathcal E]\,\frac{\varphi(x)}{Q_h}.
\]
The left side of~\eqref{eq:shift} is therefore at most
\(\beta_{h+1}(k)\) if every item \(x\) that can have both labels
satisfies
\[
 \Pr[x\in A_s\mid\mathcal E,\ L_x]\le
 \Pr[x\in A_s\mid\mathcal E,\ x\text{ has label }(i,h+1,k)].
\]
To see this, fix the data of all other items. By~\eqref{eq:score} and
\eqref{eq:perturbed}, including \(x\) is worth at most
\(w_k(b_h+\eta_h+t)\) with the first label and at least
\(w_kb_{h+1}=w_k(b_h+2\eta_h)\) with the second. The second amount is
larger because \(t<\eta_h\). Thus inclusion under the first label forces inclusion under the second.
\end{proof}

\subsection{Matching own items with pool items}\label{sec:matching}

The pool enters now. An item of the pool has passed one more family of
tests than her own items, those of groups with \(i\). As soon as she reads
one of them, the pool item is worth more to her than her cheaper items at
the same scale.

\begin{lemma}[The pool attracts]\label{lem:attract}
Let \(s\) be a true plan and let \(k\le h<r\le R\). If \(|I_h|=d_h-1\),
then the pool items of scale \(r\) in \(A_s\) have expected weight at
least \(m\beta_r(k)\) given \(\mathcal E\).
\end{lemma}

\begin{proof}
We take an item \(x\) with \(q_r(x)>0\) and fix the data of all other items.
Suppose first that \(x\) has label \((i,r,k)\). It is discounted, and
including it is worth at most \((1+\delta)w_k\). Suppose now that \(x\) is
in the pool at scale \(r\). It has passed the tests of all groups of
\(d_h\) bidders at scale \(h\), and \(I_h\cup\{i\}\) is one of them. The
plan is true, so \(\chi_{s,h}(x)=1\), and including \(x\) is worth at
least \(2w_h-2tw_R>(1+\delta)w_k\). If \(A_s\) contains \(x\) in the first
case, it thus contains \(x\) in the second. By~\eqref{eq:alike} the
expected weight in question is
\begin{align*}
 &w_r\sum_xq_r(x)\Pr[x\in A_s\mid\mathcal E,\ x\text{ is in the pool at scale }r]\\
 &\qquad\ge w_r\sum_xq_r(x)\Pr[x\in A_s\mid\mathcal E,\ x\text{ has label }(i,r,k)]
 =m\beta_r(k).\qedhere
\end{align*}
\end{proof}

We now take \(\lambda=1\) and match scales as in Section~\ref{sec:ideas}.

\begin{proposition}[Own items against pool items]\label{prop:true}
Let \(s\) be a nearly optimal true plan. Then
\[
 \E\bigl[\own_i(A_s)-\pool(A_s)\mid\mathcal E\bigr]\le\delta Rm+o(m).
\]
\end{proposition}

\begin{proof}
Put \(I_R=I_{R-1}\). The sizes \(|I_1|\le\cdots\le|I_R|\) lie between
\(0\) and \(n-1\), so they are constant on each of at most \(n\)
intervals of scales. Consider a scale \(k\) with \(|I_k|=q\) and let
\(r=k+B^{n-q-1}\). We match \(k\) with \(r\) if \(r\) lies in the same
interval and no multiple of \(B^{n-q}\) is among \(k,\ldots,r-1\).

Let \(k\) and \(r\) be matched. Exactly one of the scales
\(k,\ldots,r-1\) is a multiple of \(B^{n-q-1}\). By~\eqref{eq:scales} we
have \(d_h\ge q+1\) for all of them, with equality at this one. Hence
Lemma~\ref{lem:up} applies at each of these scales, and
Lemma~\ref{lem:attract} applies at the one with \(d_h=q+1\). The pool
items of scale \(r\) in \(A_s\) have expected weight at least
\[
 m\beta_r(k)\ge m\Bigl(\beta_k(k)-(r-k)\frac{\delta}{R}\Bigr)
 \ge m\Bigl(\beta_k(k)-\frac{\delta}{B}\Bigr).
\]
Different scales \(k\) have different partners \(r\), since the shift is
the same within an interval.

Which scales have no partner? In an interval with \(q\) names, \(r\)
lies outside the interval for at most \(B^{n-q-1}\) scales \(k\). There
are \(B^q-1\) multiples of \(B^{n-q}\) below \(R\), and each rules out
\(B^{n-q-1}\) scales \(k\). This makes at most \(B^{n-1}\) scales in each
interval and at most \(nB^{n-1}=nR/B\le\delta R/2\) scales altogether.
Each of them adds at most \((1+o(1))m\) to~\eqref{eq:ownsum}. Therefore
\[
 \E[\own_i(A_s)\mid\mathcal E]\le\E[\pool(A_s)\mid\mathcal E]
 +\frac{\delta}{B}Rm+\frac{\delta}{2}Rm+o(m).\qedhere
\]
\end{proof}

\section{What a Price List Reveals}\label{sec:menu}

In Section~\ref{sec:fixed} the others reported valuations built from an
independent copy of the bits of bidder \(i\). We now return to their true
reports. Two things are left to show. The original price list leads to nearly
the same result, and wrong names are of no use to bidder \(i\). Both rest
on one comparison. By Lemma~\ref{lem:menus} a price list carries at most
\(C+m\) bits of information, and with high probability each symbol has far more candidate
values than that.

\subsection{The right name stays hidden}\label{sec:hidden}

A price list can react to a test through the opponents' reports or
through the ownership labels. We first work under a law that removes
the second dependence at the scale under study. Under that law the
entries at the true name form one of many independent rows.

\begin{lemma}[A fresh copy]\label{lem:copy}
Let \(\mathcal V\) consist of all names, lists, private integers, and
labels, the bits of all groups without \(i\), and those bits of \(i\) that
belong to her true tails. If the communication is at most
\(2^{\gamma m}\), then
replacing all bits of \(i\) in the valuations of the others by an
independent copy changes the joint distribution of \(\mathcal V\) and the
price list by \(e^{-\Omega(m)}\) in total variation.
\end{lemma}

\begin{proof}
We replace one scale at a time in the opponents' reports, starting
with the lowest. At scale \(h\), let \(p\) use copies below \(h\) and
original tables from \(h\) on. Let \(p'\) use a copy at \(h\) as
well. We first compare the two experiments under \(P_h\), with no pool
labels.

\proofstep{What we keep fixed}
Let \(\sigma\) be symbol \(h\) of bidder \(i\). For each possible
symbol \(u\), let \(T^u\) consist of all entries of the tables of
\(i\) at \(h\) with her tail equal to \(u\) followed by her true
symbols after \(h\). We include every assignment to the other members
of each group. We call this array a row.

We condition on the names except \(\sigma\), all lists, all private
integers, the owned labels and all tables without \(i\). Above \(h\)
we also fix the original tables of \(i\). Below \(h\) we fix their
copies and the values in the original rows at her true tails, indexed
only by the other members' tails, groups and items.
We leave \emph{all} entries of the tables of \(i\) at \(h\) random,
both original and copied.

The lower rows have the same law for every \(\sigma\). Given their
values, the likelihood of the owned labels under \(P_h\) does not
depend on \(\sigma\). Indeed, labels through \(h\) use only lower
tests, and higher labels use no tests. Thus by Bayes' rule \(\sigma\)
is uniform on the intersection \(\Sigma\) of the opponents' lists
for this symbol. Each possible true symbol in the intersection gives
the same likelihood to those lists.

\proofstep{A uniform row}
Under this conditioning the original table at \(h\) and its copy
are independent with the same law, also independent of \(\sigma\).
Each opponent uses her own lists of candidates for \(i\)'s name
and needs no indication of the correct symbol.
Consequently \(p\) and \(p'\) apply the same function to the two
entire tables. The function can use entries outside the rows indexed
by \(\Sigma\). In particular, for a fixed \(\sigma=u\), the law of
\((T^u,p')\) is exactly the product of the marginals of \(T^u\)
and \(p\).

Following Farhadi's random table argument~\cite[proof of Lemma~4.1]{far26},
we sum the information that the price list reveals about individual
rows. Since the rows are independent, the entropy chain rule gives, in bits,
\[
 \sum_{u\in\Sigma} I(p;T^u)\le \operatorname{Ent}(p)\le C+m .
\]
Here \(I\) denotes mutual information and \(\operatorname{Ent}(p)\) denotes entropy.
Pinsker's inequality and Cauchy--Schwarz bound the mean over \(u\)
of the total variation distances between \((T^u,p)\) and
\((T^u,p')\) by \(\sqrt{(C+m)/|\Sigma|}\).
Besides the true symbol the intersection has a binomial count with
mean \((\ceil{e^{c_hm}}-1)e^{-(n-1)\kappa m}\). Since
\(\kappa\le c_h/(4n)\), Chernoff's bound gives
\(|\Sigma|\ge e^{c_hm/2}\) except with probability at most \(e^{-m}\).
Using \(C\le 2^{\gamma m}\le e^{c_hm/32}\), we obtain distance at most
\(e^{-c_hm/8}\) after averaging over the conditioning for large \(m\).

\proofstep{Restoring the labels}
The data we kept, together with \(\sigma,T^\sigma\), determine
\(\mathcal V\) without the pool labels. They also determine the
density in Lemma~\ref{lem:reference}, since the density uses only
true tests and owned labels. Weighting both laws by this same
function multiplies the distance by at most \(e^{c_hm/32}\).
Given these data the remaining pool labels have the same conditional
law in both experiments, since their probabilities use only true
tests and ownership. Drawing them cannot increase the distance.
Summing over scales gives the bound
\[
 \sum_{h<R} e^{-c_hm/16}\le R e^{-c_{R-1}m/16}.\qedhere
\]
\end{proof}

\subsection{Wrong names do not pay}\label{sec:wrong}

Section~\ref{sec:fixed} considered only true plans. The next lemma says
that bidder \(i\) has no better ones.

\begin{lemma}[Wrong names]\label{lem:wrong}
Let the communication be at most \(2^{\gamma m}\), and let \(p\) be the
price list after all bits of \(i\) in the valuations of the others have
been replaced by the copy. With probability \(1-o(1)\) the following
holds for every bundle \(S\) that maximizes \(v_i-p\) over the nonempty
bundles. Every plan \(s\) with \(\score_s(S)=v_i(S)\) is true.
\end{lemma}

The proof is in \hyperref[app:wrong]{Appendix~\ref*{app:wrong}}. Its idea
is as follows. Fix the first scale \(h\) at which bidder \(i\) uses a wrong tail.
Dropping the wrong tails at \(h\) saves at least \(l_hm\) in fees. The tests of a
wrong name are noise, and she can replace predictions based on this noise
by random ones, using her private integers. What she may lose is a chance
agreement between the noise and the prices. A price list can agree with
the noise of some names. There are at most \(2^{C+m}\) lists, and a union
bound shows that with high probability none of them agrees with \(C+m\) plans whose wrong names are
all different. For each list at this scale, fewer than \(n(C+m)\) wrong tails suffice to hit
all such plans. We can choose this set for the actual price list
without looking at bidder \(i\)'s own candidate lists. Each selected
tail is available with probability at most \(e^{-\kappa m}\).

\subsection{Back to the true reports}\label{sec:back}

\begin{proof}[Proof of Proposition~\ref{prop:key}]
We take \(\lambda=1\). For a price list \(p\) we consider all nonempty bundles \(S\) that maximize
\(v_i-p\). Let \(\Delta\) be the largest value of
\(\own_i(S)-\pool(S)\) among them, or zero if this value is negative. Then
\(\Delta\) is a function of \(\mathcal V\) and \(p\), and
\(0\le\Delta\le w_Rm\).

If \(p\) is the true price list, then \(S_i\) is empty or one of these
bundles by Lemma~\ref{lem:menus}. Hence
\(\E[\own_i(S_i)-\pool(S_i)]\le\E\Delta\). By Lemma~\ref{lem:copy} the
right side changes by at most \(w_Rm\,e^{-\Omega(m)}=o(m)\) when we
replace the bits of \(i\) in the valuations of the others by the copy.
With the new price list the following holds with probability \(1-o(1)\)
for every nonempty bundle \(S\) that maximizes \(v_i-p\). Some plan \(s\)
attains \(v_i(S)\), and it is true by Lemma~\ref{lem:wrong} and nearly
optimal by Lemma~\ref{lem:plan}. Lemma~\ref{lem:plan} and
Proposition~\ref{prop:true} then give
\[
 \own_i(S)-\pool(S)\le
 \E\bigl[\own_i(A_s)-\pool(A_s)\mid\mathcal E\bigr]+o(m)
 \le\delta Rm+o(m).
\]
On the exceptional event we use \(\Delta\le w_Rm\). Thus
\[
 \E[\own_i(S_i)-\pool(S_i)]\le\delta Rm+o(m).\qedhere
\]
\end{proof}

\section{Growing Numbers of Bidders}\label{sec:growth}

Theorem~\ref{thm:main} fixes the number of bidders and then lets the
number of items grow. We now let both grow together.

\begin{theorem}[Growing numbers of bidders]\label{thm:growth}
The following holds for all sufficiently large \(m\) and all integers
\(2\le n\le\frac13\ln\ln\ln m\). Every universally truthful auction for
\(n\) bidders with XOS valuations over \(m\) items and communication at
most \(2^{m\exp(-\sqrt{\ln m})}\) has expected welfare less than
\(\frac3n\OPT(v)\) on some profile \(v\).
\end{theorem}

This communication budget exceeds every polynomial in \(m\).
Taking \(n=\floor{\ln\ln\ln m/3}\) gives a worst-case approximation
factor of order at least \(\ln\ln\ln m\), even for protocols with
communication polynomial in \(n,m\). Here the approximation factor is
the reciprocal of the guaranteed welfare fraction.

If the budget in the theorem continues to hold for larger \(n\), we
can add bidders with zero valuations. Their messages can be simulated
from the transcript and the draw. Restricting the auction to these
reports and discarding their bundles preserves truthfulness and
welfare for the remaining bidders. Thus under this same budget the
factor is \(\Omega(\min\{n,\ln\ln\ln m\})\) for all \(n\ge 2\).

\paragraph{Where the three logarithms come from.}
We need many items even at the highest scale, where the expected
number per bidder is \(m/w_R\). In Appendix~\ref{app:growthproof}
the logarithm of the weight grows by a factor of \(10^6 n2^n\)
from one scale to the next. Thus \(\ln\ln w_R\) is of order \(nR\).
Choosing \(R\) exponential in \(n\) allows \(m\) to dominate this
weight for \(n\) up to a constant times \(\ln\ln\ln m\). The
earlier choice \(R=B^n\) with \(B\ge 2n/\delta\) would use too
many scales.

\paragraph{Fewer scales.}
For the matching in Section~\ref{sec:matching} an own scale \(k\) was matched
with a pool scale \(r>k\), one to one. The last scales of each
interval had no partner, and we chose \(B\) large to make them
negligible. Suppose instead that a pool scale may serve as the partner of
two scales. The leading term in the comparison of expected weights
then counts the pool twice.
In return almost every scale finds a partner. Divide an interval of \(T\)
scales into parts of length about \(T/2\), \(T/4\), and so on down to a
single scale. Each part is about as long as all later parts together, so
two places at each later scale are enough for all of them. Within a full interval only its
last scale lacks a partner. We use this division at intermediate levels of a nested partition,
starting with equal intervals and ending with singletons. We test groups of size
\(d_h\) at scale \(h\) if the scales \(h\) and \(h+1\) are first separated
in the \(d_h\)-th division.

\begin{lemma}[Assigning scales]\label{lem:assign}
Let \(n\ge2\) and \(R=8^n(64n^2)^3\). There are numbers
\(d_1,\ldots,d_{R-1}\in\{1,\ldots,n\}\) such that for all integers
\(0\le q_1\le\cdots\le q_R\le n-1\) there is a map \(k\mapsto r(k)>k\)
with the following properties. It is defined for all but at most
\(R/(16n)\) of the scales \(k\), it takes every value at most twice, and
\[
 q_{r(k)}=q_k,\qquad \min_{k\le h<r(k)}d_h=q_k+1 .
\]
\end{lemma}

Here \(q_k\) stands for the number of names that a bidder uses at scale
\(k\). For a true plan the last condition says that she cannot read the tests of
\(d_h\) other bidders at any scale between \(k\) and \(r(k)\), and that at
one of these scales she reads the test of a group of \(d_h\) bidders that
includes her. These are the two facts that Section~\ref{sec:fixed} needs.
We prove the lemma in \hyperref[app:assign]{Appendix~\ref*{app:assign}}.
The rest of the argument is that of Sections~\ref{sec:inputs}
to~\ref{sec:menu}. \hyperref[app:growthproof]{Appendix~\ref*{app:growthproof}}
gives explicit constants and shows that all error terms remain small when
\(n\) grows with \(m\).

\section{Discussion}\label{sec:discussion}

With a fixed number of bidders and a worst-case guarantee, selling
one bundle attains the best constant available to a universally
truthful auction with polynomial communication. Any fixed positive
improvement requires exponentially many bits. This leaves room for
improvements that vanish with the number of items and for much better
performance on particular inputs.

A seller who wants to guard against poor performance can toss a fair
coin independently of the reports. On one outcome she sells the whole
bundle. On the other she runs any universally truthful auction.
The mixture is universally truthful. On each input its expected
welfare is at least half the bundling guarantee and at least half
the expected welfare of the second auction, since both are nonnegative.

\paragraph{How fast must the guarantee fall?}
Theorem~\ref{thm:growth} gives a worst-case factor of order at least
\(\log\log\log m\) when we can choose the number of bidders.
Rubinstein and Singla~\cite[Theorem~1.2]{rs26} obtain an \(O(\log\log m)\) factor in expected welfare for XOS
bidders who arrive in a uniformly random order. What is the optimal rate with
a worst-case bit budget? Our bound depends on how fast the weights
increase. Could slower weight growth still prevent a bidder's price
list from distinguishing her own items from the pool?

\paragraph{Do lotteries help?}
Truthfulness in expectation requires only that reporting the truth
maximize expected utility over the random draw. A bidder may then
face lotteries over bundles. Our proof fixes the draw to obtain a
price for each obtainable bundle. With only polynomially many value
queries, Dughmi and Vondr\'ak~\cite[Theorem~5.1]{dv15} rule out a
constant guarantee for truthful-in-expectation auctions even for
submodular bidders. Can a truthful-in-expectation auction with
polynomial communication guarantee a constant fraction for
subadditive bidders?

\paragraph{What if marginal values decrease?}
Submodular valuations are XOS. To see this, order the items and
give each item its marginal value after the items preceding it.
These weights underestimate the value of every set by diminishing
marginal values, and give equality on each prefix. Every set is a
prefix of some ordering. Our construction takes maxima of additive
valuations without imposing diminishing marginal values. For two
submodular bidders, Qiu~\cite[Theorem~1.7]{qiu26} gives a universally
truthful auction with polynomial communication that guarantees
\((\sqrt{5}-1)/2\) of optimal welfare, above the \(1/2\) threshold
for two XOS bidders. Can a universally truthful auction with polynomial
communication guarantee a positive constant independent of the number
of submodular bidders?

\paragraph{Is the worst case essential?}
We bound communication on every profile and every draw. An auction
might use few bits in expectation on each profile and many on a few
draws. Cutting off a long transcript may give bidders a reason to
deviate. Does this weaker communication requirement change the best
guarantee?

\Needspace{21\baselineskip}
\section*{AI Use Statement}
\phantomsection
\addcontentsline{toc}{section}{AI Use Statement}

We used OpenAI's Codex and Anthropic's Claude in preparing this paper.
We first let Codex work on Dobzinski's question~\cite{dob26} on its own.
In a single day in December 2026 it wrote 17 research notes and tried
more than ten constructions and reductions. It collected many
intermediate results and found no proof. Every attempt ended at the same
difficulty. A truthful auction with little communication can still set
separate prices for exponentially many bundles, and Codex found no way to
control these prices. It was stuck. Appendix~\ref{app:failed} describes
the main attempts and shows where each of them failed.

The breakthrough came at our prompting. We noticed the recent paper of
Qiu and Rubinstein~\cite{qr26} and related work on the preprint server
Hexagon. None of the earlier notes had drawn on either. We saw a possible
mathematical connection to this problem and told Codex to try to carry
the ideas over. This was the turning point. Codex stopped trying to
restrict menus directly and reorganized its whole strategy. From Qiu and
Rubinstein it took hidden random names and predictions through utility
maximization, from Agrawal~\cite{agr26} items that no bidder needs, and
from Farhadi~\cite[Section~4]{far26} lookups in random tables. It
combined them into a new distribution of hard inputs and a complete
candidate proof for four bidders. Codex reported that this round took
about 42 minutes and 1.06 million tokens, including the work of its
subagents.

We regard the human contribution to this proof as indispensable. Codex
had met the same obstacle again and again and did not find a way around
it. We recognized the connection between two problems that look different
and chose the direction that led to the proof. The AI systems then
contributed derivation, construction, and checking on a large scale. In
our judgment, without our intervention Codex would have needed much more
time and computation, and it might still not have found this proof. We
see this project as a model of human--AI collaboration.

Claude reviewed successive versions of the proof and suggested that the
argument might extend to every fixed number of bidders, to auctions that
are truthful only for XOS valuations, to randomized auctions, and to a
number of bidders that grows with \(m\). We decided to pursue these
extensions, and Codex derived Theorems~\ref{thm:main}
and~\ref{thm:growth}. Claude drafted the manuscript from
these notes and drew the figures. Codex revised the proofs following
an independent AI review of the manuscript. These reviews concern
natural-language arguments and do not constitute formal verification.

\clearpage
\begingroup
\small
\bibliographystyle{alpha}
\bibliography{references}
\endgroup

\clearpage
\appendix
\numberwithin{equation}{section}
\section{Omitted Proofs}\label{app:proofs}

\subsection{Few price lists}\label{app:menus}

\begin{proof}[Proof of Lemma~\ref{lem:menus}]
We turn a price list into a report and let the auction identify it.

Fix \(v_{-i}\). A bundle is \emph{obtainable} if bidder \(i\) receives it
under some report. By truthfulness she pays an amount \(P(S)\) for an
obtainable bundle \(S\) that does not depend on her report, and she
receives an obtainable bundle that maximizes \(v_i(S)-P(S)\). This is the
\technique{taxation principle}. If no valuation with integer values at
most \(H\) brings her a nonempty bundle, the lemma asks nothing of the
price list, and we may reuse any list from the other cases. If there are no
other cases, a single all-zero list suffices.

\proofstep{The price list}
For a nonempty obtainable bundle \(S\) let \(c(S)\) be \(P(S)\) less the
smallest price of such a bundle. For all other nonempty bundles let
\(c(S)=\infty\). Then \(c\ge0\), and \(c(S)=0\) for some \(S\). We define
\[
 p(S)=\min\Bigl\{H+1,\ \min_{S'\supseteq S}\floor{c(S')}\Bigr\}
 \qquad\text{for }S\neq\emptyset .
\]
These are integers between \(0\) and \(H+1\) with \(p\le\floor c\), and
\(p(S)\le p(T)\) for \(S\subseteq T\).

Suppose \(v_i\) has integer values at most \(H\) and brings her the
nonempty bundle \(S\). A comparison with a bundle at which \(c\) vanishes
shows \(c(S)\le v_i(S)\). Now let \(T\) be any nonempty bundle. If
\(p(T)=H+1\), then \(v_i(T)-p(T)<0\le v_i(S)-c(S)\le v_i(S)-p(S)\).
Otherwise \(p(T)=\floor{c(T')}\) for some \(T'\supseteq T\). Since the
values are integers,
\[
 v_i(T)-p(T)\le v_i(T')-\floor{c(T')}=\ceil{v_i(T')-c(T')}
 \le\ceil{v_i(S)-c(S)}=v_i(S)-\floor{c(S)}\le v_i(S)-p(S).
\]
So \(S\) maximizes \(v_i-p\) over the nonempty bundles.

\proofstep{A price list as a report}
Let \(v_p(\emptyset)=0\) and \(v_p(S)=m(H+1)+p(S)\) for \(S\neq\emptyset\).
Its values are at most \((m+1)(H+1)\le m^3\).
To see that it is XOS, we split \(v_p(S)\) into integers over
the items of \(S\) as evenly as possible, so that every item of \(S\)
receives at least \(H+1\). The resulting additive valuation gives
\(v_p(S)\) to \(S\) and to every \(T\supseteq S\), and
\(v_p(T)\ge v_p(S)\). If \(T\) is nonempty and misses an item of \(S\), it
receives at most \(v_p(S)-(H+1)\le m(H+1)\le v_p(T)\).

Suppose bidder \(i\) reports \(v_p\). We claim that she receives a
nonempty bundle \(S\), and that \(c(S)=p(S)\). Among the nonempty bundles
she prefers those with the largest \(p(S)-c(S)\). This difference is never
positive, and it is zero wherever \(c\) vanishes. The second part follows.
For the first part, suppose that the empty bundle is obtainable. Some
valuation with values at most \(H\) preferred a nonempty bundle, so the
smallest price of a nonempty bundle exceeds \(P(\emptyset)\) by at most
\(H\). Under \(v_p\) every nonempty bundle is worth more than \(H\).

\proofstep{Counting}
We let \(v_{-i}\) lead to \(c\) and \(p\), and let \(v_{-i}'\) lead to
\(c'\) and \(p'\). Suppose that the report \(v_p\) against \(v_{-i}\) and
the report \(v_{p'}\) against \(v_{-i}'\) produce the same messages and
the same bundle \(S\). The messages stay the same if we exchange the two
reports of bidder \(i\). She infers her bundle from the messages and her
own valuation, so she also receives \(S\) when she reports \(v_p\) against
\(v_{-i}'\). For every nonempty \(T\) this gives
\begin{equation}\label{eq:exchange}
 p(T)-c'(T)\le p(S)-c'(S)=p(S)-p'(S).
\end{equation}
We claim that \(p(T)-p'(T)\le p(S)-p'(S)\) for all nonempty \(T\). If
\(p'(T)\le H\), choose \(T'\supseteq T\) with \(\floor{c'(T')}=p'(T)\).
Since \(p(T)\le p(T')\) and all values of \(p\) and \(p'\) are integers,
the claim follows from~\eqref{eq:exchange} for \(T'\). If \(p'(T)=H+1\),
the left side is at most zero, and the right side is nonnegative
by~\eqref{eq:exchange} for a bundle at which \(c'\) vanishes. We may exchange the roles of \(p\) and \(p'\), so \(p-p'\) is
constant. Both lists have minimum zero, and therefore \(p=p'\). The protocol tree has at most \(2^C\) leaves. Each leaf allows at most
\(2^m\) bundles, giving the claimed bound.
\end{proof}

\subsection{The inputs}\label{app:inputs}

\begin{proof}[Proof of Lemma~\ref{lem:inputs}]
\emph{Part (a).} For a fixed plan the score of a nonempty bundle is a
constant plus a sum of nonnegative values of its items. By
\eqref{eq:small} the constant is nonnegative. For each item \(y\) consider
the additive valuation that gives the constant to \(y\) in addition to the
value of \(y\). The maximum of these valuations over \(y\in M\) is the
score of every nonempty bundle. Hence \(v_i\) is XOS. All numbers
in~\eqref{eq:score} except \(m\) are rational and do not depend on \(m\).
Since the weights at least double from scale to scale, no value exceeds
\((1+4w_R)m\).

\emph{Part (b).} Fix a scale \(g<R\), a group \(J\), and an assignment
\(\tau\) of tails. The number of items \(x\) with \(T_{J,g}(\tau,x)=1\)
exceeds \(2\eta_gm\) with probability at most \(e^{-\eta_gm/3}\) by
\technique{Chernoff's bound}. The exponents \(c_g\) at least halve from
scale to scale, so there are at most \(2^{n+nR}e^{2nc_gm}\) choices of
\(J\) and \(\tau\). By~\eqref{eq:names} the exponent \(2nc_g\) is much
smaller than \(\eta_g/3\). With probability \(1-o(1)\) the bound
\(2\eta_gm\) thus holds for all scales, groups, and tails. The fees at
scale \(g\) are then at most \(nl_gm\), the predictions contribute at most
\(w_g\eta_gm\), and the items not owned by the bidder at most
\(4w_g\eta_gm\). We sum over \(g>h\), or over all \(g\), and
use~\eqref{eq:small}.

\emph{Part (c).} The plan without names and with zero predictions shows
that the set of all her items is worth at least \(\own_i(M)\) to bidder
\(i\). These sets are disjoint. Hence \(\OPT(v)\ge\sum_i\own_i(M)\), and
\eqref{eq:totals} gives the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:reference}]
We obtain independence because \(P_h\) uses only tests below \(h\)
to choose the owned labels. For the density we compare the two
probabilities of each owned label, given the names and the bits. They
agree at the scales \(r\le h\). For \(r>h\) the true probability of the
label \((j,r,k)\) is at most the one under \(P_h\), because
\(\theta_{N,r}\le\theta_{-j,r}\). The probability that an item has no
owner is at least \(3/4\) under both laws. The true one is larger by at
most
\[
 \sum_{r>h}\frac{n}{w_r\theta_{N,r}}\le\sum_{r>h}\frac{2^{-r}c_{r-1}}{64}
 \le\frac{c_h}{64}
\]
by~\eqref{eq:rare}. The ratio is therefore at most \(1+c_h/48\) for each
item, and the product over all items is at most \(e^{c_hm/48}\). It
depends only on the tests and the labels.
\end{proof}

\subsection{Wrong names}\label{app:wrong}

\begin{proof}[Proof of Lemma~\ref{lem:wrong}]
In this proof we allow plans with arbitrary strings of symbols as tails. A
plan is \emph{available} if all its symbols are on the lists of bidder
\(i\). We compare every plan that uses wrong names with a true plan that
drops them. Wrong names bring nothing on average (Step~2). The actual
price list may favor some of them, but most likely none that she holds
(Step~3). The saved fee then decides the comparison (Step~4).

\proofstep{The true plan for the comparison}
Consider a plan \(s\) that is not true, and let \(h\) be the lowest scale
at which it uses a wrong tail. A bidder whose tail was right at a lower
scale also has the right tail at scale \(h\). Thus each bidder with a wrong
tail at \(h\) first enters at \(h\).

We compare \(s\) with the following true plan \(s^\circ\). Below scale
\(h\) it equals \(s\). At all scales from \(h\) on it uses those names in
\(I_h\) that \(s\) gets right. Above scale \(h\) all its predictions are
zero. At scale \(h\) it applies a rule \(a_{s^\circ}\) that we now
choose. Under \(P_h\), given the true names and the true tests without \(i\), the
prediction \(a_s(x)\) is random, because it depends on \(\xi_{ih}(x)\) and
on bits of wrong tails. The conditional law uses only the tests for groups of retained
names, since every other prediction input involving a wrong tail
is an independent bit. The rule \(a_{s^\circ}\) uses \(\xi_{ih}(x)\) to
imitate this distribution. It takes at most \(1/l_h+1\) values, so the
imitation is exact up to \(1/(l_hK_h)\le l_h/(100w_h)\) in total
variation.

For a price list \(\bar p\) let \(\net_s(\bar p)\) be the maximum over
\(S\neq\emptyset\) of \(\score_s(S)-\bar p(S)\), where we leave out the
fees at scale \(h\) and all fees, predictions, and items not owned by
\(i\) above scale \(h\). It depends on \(s\) only through the names and
predictions up to scale \(h\). Write \(\zeta_h=l_h^2/(10^4w_h^2)\) for the rate in the tail bound. There
are only \(O(e^{2nc_hm})\) such choices, and by~\eqref{eq:names} this is
at most \(e^{\zeta_h m/4}\) for large \(m\).

\proofstep{On average wrong names do not help}
We work under \(P_h\). We fix all names, all ownership labels
(including bidder \(i\)'s at every scale), all copies used by the
opponents, their candidate lists and their private integers. We
also fix the original tables and bidder \(i\)'s private integers
outside scale \(h\). At \(h\) we fix the true tests of groups
without \(i\). We leave her candidate lists unobserved.
By Lemma~\ref{lem:reference}, at \(h\) the remaining original
entries and her private integers are independent with their original
laws. Throughout Steps 2 and 3 expectations are conditional on the
data just fixed. We choose a fixed price list \(\bar p\). The plans \(s\) and \(s^\circ\) differ in their
predictions for the items that \(i\) owns at scale \(h\) and in the bits
that they read for the items she does not own. The latter are independent
and equal to one with probability \(\eta_h\) in both cases. The
distributions of the predictions differ by at most \(l_h/(100w_h)\) for
each item. We couple predictions independently across items.
A mismatch changes the score at any bundle by at most \(w_h\)
since the prediction term has range at most \(w_k\eta_h\)
for fixed membership. The tests for nonowned items can be coupled
identically. Taking maxima gives
\[
 \E\net_s(\bar p)\le\E\net_{s^\circ}(\bar p)+\frac{l_hm}{100}.
\]

\proofstep{A price list agrees with the noise of few names}
The copied price list depends on the bits of all groups without \(i\),
including those at wrong tails. We say that \(s\) is \emph{tuned} to
\(\bar p\) if
\[
 \E\bigl[\net_s(\bar p)\mid\mathcal B\bigr]
 >\E\bigl[\net_{s^\circ}(\bar p)\mid\mathcal B\bigr]+\frac{3l_hm}{100},
\]
where \(\mathcal B\) adds all remaining original entries of groups
without \(i\) at \(h\) to the data fixed in Step 2. It determines
the actual copied price list \(p\). Through these bits an
item changes the left side by at most \(\frac32w_h\eta_h\le w_h\), and it
does not change the right side. By Step~2 and McDiarmid's inequality
\(s\) is tuned to \(\bar p\) with probability at most
\(e^{-8\zeta_h m}\le e^{-\zeta_h m}\).

Consider plans of which no two share a wrong tail of the same bidder. The
entries with a wrong tail that they read at \(h\) in groups without
\(i\) are disjoint. Only these entries are newly revealed in
\(\mathcal B\) and relevant to those comparisons, so the events
that they are tuned to \(\bar p\) are independent. Let \(q=C+m\). The probability
that some list in the collection of Lemma~\ref{lem:menus} has \(q\) such
plans tuned to it is at most
\[
 2^{C+m}\bigl(e^{\zeta_h m/4}e^{-\zeta_h m}\bigr)^q
 \le\bigl(2e^{-3\zeta_h m/4}\bigr)^{C+m}=e^{-\Omega(m^2)}
\]
under \(P_h\) and tends to zero under the true distribution as well by
Lemma~\ref{lem:reference}. Outside this event we take, in a fixed order, a largest family of
such plans that are tuned to the actual list \(p\). It contains fewer than
\(q\) plans and fewer than \(nq\) wrong tails, and every plan tuned to
\(p\) uses one of these tails. Which tails they are does not depend on the
lists of bidder \(i\). Each of them contains a wrong symbol and is thus
available with probability at most \(e^{-\kappa m}\). Since
\(C\le2^{\gamma m}\le e^{\kappa m/4}\), with probability \(1-o(1)\) no
available plan is tuned to \(p\).

\proofstep{Dropping the wrong names pays}
We condition on exactly \(\mathcal B\) under \(P_h\). The list \(p\)
is fixed and the remaining random variables are the original bits
of \(i\) at scale \(h\) and her private integers there. Thus the means
in Step 3 evaluated at \(\bar p=p\) are the conditional means for
this comparison. An item changes \(\net_s(p)\) by at most
\(2w_h\). By McDiarmid's inequality \(\net_s(p)\) is within
\(2l_hm/100\) of its conditional mean with probability at least
\(1-2e^{-2\zeta_h m}\). By~\eqref{eq:names} and Lemma~\ref{lem:reference}
this holds for all comparisons and both plans at once with
probability \(1-o(1)\) under the true distribution. Indeed, we
first average the conditional error bound under \(P_h\) and then
multiply the union bound by \(e^{c_hm/32}\). The means in the
comparison remain the reference means. For every available plan \(s\) that is not true we
obtain
\[
 \net_s(p)\le\net_{s^\circ}(p)+\frac{7l_hm}{100}.
\]
The plan \(s^\circ\) starts to use at least one name less at scale \(h\)
and saves a fee of \(l_hm\). Above scale \(h\) it pays no fees, predicts zero and has
nonnegative contributions from other items. By Lemma~\ref{lem:inputs}(b)
the corresponding terms of \(s\) add at most \(l_hm/100\).
Therefore
\[
 \max_{S\neq\emptyset}\bigl(\score_{s^\circ}(S)-p(S)\bigr)
 \ge\max_{S\neq\emptyset}\bigl(\score_s(S)-p(S)\bigr)
   +l_hm-\frac{8l_hm}{100}.
\]
The plan \(s^\circ\) is available, since true symbols are on all lists. So
\(s\) does not attain \(v_i(S)\) at any bundle \(S\) that maximizes
\(v_i-p\) over the nonempty bundles. There are \(R-1\) scales \(h\), and
this holds for all of them with probability \(1-o(1)\).
\end{proof}

\section{Growing Numbers of Bidders}\label{app:growth}

\subsection{Assigning scales}\label{app:assign}

\begin{proof}[Proof of Lemma~\ref{lem:assign}]
Let \(J=64n^2\), so that \(R=8^nJ^3\). We divide the scales into intervals
of depth \(0,1,\ldots,n\). The only
interval of depth \(0\) is \(\{1,\ldots,R\}\). We divide it into \(J\)
intervals of depth \(1\) of equal length \(R/J\). For \(1\le s\le n-2\) we
divide every interval of depth \(s\) from left to right. If \(T\) of its
scales are left, the next interval of depth \(s+1\) consists of the first
\(\ceil{T/2}\) of them. The intervals of depth \(n\) are the single
scales. Let \(d_h\) be the smallest depth at which \(h\) and \(h+1\) lie
in different intervals.

\proofstep{There are few intervals}
If \(z=\ceil{T/2}\), then \(\sqrt z\le\sqrt8\,(\sqrt T-\sqrt{T-z})\). We
sum this over the parts of an interval \(A\) of depth \(s\) with
\(1\le s\le n-2\). The square roots of their lengths add up to at most
\(\sqrt{8|A|}\). Hence the square roots of the lengths of all intervals of
depth \(s\) add up to at most \(8^{(s-1)/2}\sqrt{JR}\) for every
\(1\le s\le n-1\). As each length is at least one, there are at most
\[
 \sum_{s=1}^{n-1}8^{(s-1)/2}\sqrt{JR}\le n8^{n/2}\sqrt{JR}=\frac{nR}J
\]
intervals of the depths \(1,\ldots,n-1\).

\proofstep{The map}
The scales \(k\) with \(q_k=q\) are consecutive. For \(q=0\) we set
\(r(k)=k+R/J\) if this scale has \(q_{r(k)}=0\) as well. It lies in the
next interval of depth \(1\). At most \(R/J\) scales are left without a
partner.

Let \(q\ge1\). We use only those intervals of depth \(q\) that lie
completely in the range where \(q_k=q\). This excludes at most \(2R/J\)
scales. In each such interval every scale except the last receives a
partner in a later interval of depth \(q+1\). If \(q=n-1\), then
\(r(k)=k+1\) does this. If \(q\le n-2\), we assign partners to the
intervals of depth \(q+1\) from right to left. The rightmost one is a
single scale and has no partner. Consider an interval \(A'\) of depth
\(q+1\), and let \(T\) be the number of scales to the right of \(A'\)
within the interval of depth \(q\). All of them except the last have
partners, and together they use \(T-1\) of the \(2T\) places that these
scales offer. The remaining \(T+1\) places suffice for \(A'\), because its
length \(\ceil{(|A'|+T)/2}\) is at most \(T+1\).

In all cases \(k\) and \(r(k)\) lie in the same interval of depth \(q\) and
in different intervals of depth \(q+1\). Therefore \(d_h\ge q+1\) for
\(k\le h<r(k)\), with equality for at least one \(h\). By Step~1 at most
\[
 \frac RJ+(n-1)\frac{2R}J+\frac{nR}J\le\frac{3nR}J\le\frac R{16n}
\]
scales have no partner.
\end{proof}

\subsection{Constants and error terms}\label{app:growthproof}

\begin{proof}[Proof of Theorem~\ref{thm:growth}]
As in the proof of Theorem~\ref{thm:main}, it suffices to find a
distribution on which every deterministic truthful auction with the given
communication has expected welfare less than \(\frac3n\E\OPT(v)\). We use
the inputs of Section~\ref{sec:inputs} with \(\delta=1/(16n)\), with the
numbers \(R\) and \(d_h\) of Lemma~\ref{lem:assign}, and with the
constants below.

\proofstep{Weights and tests}
Let \(F=n2^n\). For \(1\le h\le R\) choose
\(W_h=R^2(10^6F)^{h-1}\) and \(w_h=2^{W_h}\).
For \(h<R\) only, set
\[
 \eta_h=2^{-5W_h},\qquad l_h=2^{-100FW_h},\qquad
 K_h=1/c_h=2^{300FW_h}.
\]
We keep \(\eta_R=0\) and take \(t=2^{-3W_R}\).
There are at most \(2^n\) groups per scale and
\(\sum_{g\le h}W_g\le 2W_h\). Hence
\[
 1/\theta_{N,h+1}\le 2^{10FW_h},\qquad
 1/Q_h\le 2^{5FW_h},\qquad \rho_{hk}\ge\delta/R.
\]
For~\eqref{eq:small} the sum \(nl_h+6w_h\eta_h\) is at most
\((n+6)2^{-4W_h}\), while \(l_{h-1}=2^{-W_h/10^4}\) for \(h>1\).
For~\eqref{eq:fee} the left side is at most
\((R/\delta)\sqrt{2n+1}\,2^{-40FW_h}\).
These estimates suffice since \(W_h\ge R^2\).
The exponent \(300FW_h\) exceeds
\(200FW_h+2W_h+\log_2(10^6 n)\), giving~\eqref{eq:names}.
The growth of \(W_{h+1}\) gives~\eqref{eq:rare} and
\(100tw_R\le l_h\).

\proofstep{Size of the parameters}
Put \(L=2^{100W_R}\). For \(2\le n\le (\ln\ln\ln m)/3\),
\[
 R=8^n(64n^2)^3\le(\ln\ln m)^{3/4},\qquad
 \ln W_R\le 2\ln R+R\ln(10^6F)\le 10nR\le(\ln\ln m)^{4/5}
\]
for large \(m\), since \((\ln 8)/3<3/4\).
Thus \(L^2\le\exp(\sqrt{\ln m})\) eventually, and \(L=m^{o(1)}\)
uniformly. The weights, the positive test and label parameters
\(\eta_h,\theta_{G,r},Q_h,\rho_{rk}\), the fees \(l_h\), the
ranges \(K_h\), the exponents \(c_h,\kappa,\gamma\), the perturbation
\(t\) and their reciprocals are at most \(L\). In particular
\(\gamma\ge1/L\), so the communication budget is at most
\(2^{\gamma m}\).

All score coefficients are dyadic. The prediction terms use at most
\(1+(5+200F)W_{R-1}\le W_R\) binary places. We can take
\(D=2^{W_R}\) in Section~\ref{sec:need}. Thus \(H=D(1+4w_R)m\)
satisfies \((m+1)(H+1)\le m^3\) for large \(m\).

\proofstep{Counting prediction rules}
Fix the true names. At each scale \(h<R\) and for each \(k\le h\)
a prediction rule has at most \(K_h 2^{2^n}\) possible records and
\(1+1/l_h\) possible outputs. Including every choice of the sets
\(I_h\), the logarithm of the number of true plans is bounded by
\[
 nR\ln 2+R^2 K_{R-1}2^{2^n}\ln(1+1/l_{R-1})\le L .
\]
Indeed \(\log_2 K_{R-1}=3W_R/10^4\), and the other factors have
binary logarithms at most \(W_R\) each. This also counts all true
prefixes. A replacement forecast in Lemma~\ref{lem:up} adds at most
\(L\) to the logarithm, since the same record bound allows every
test without \(i\).

For Lemma~\ref{lem:wrong} consider the first scale \(h\) with a
wrong tail. The choices of the rules and of the sets of names through
\(h\) satisfy the same bound as for true plans. The comparison rule
can be chosen deterministically by rounding the conditional
probabilities in a fixed order. At most \(n\) new strings are needed.
Using \(c_{g+1}\le c_g/2\), the log count is at most
\[
 L+nR\ln2+2nc_hm\le \zeta_h m/4,\qquad
 \zeta_h=l_h^2/(10^4w_h^2).
\]
Here \(nc_h\le\zeta_h/100\) and \(\zeta_h^{-1}\le 10^4 L^4\).

\proofstep{Exceptional events}
We give the error bounds before matching scales. In
Lemma~\ref{lem:inputs}(b) the exponent \(\eta_h m/3\) pays for
\(2nc_hm+(n+nR)\ln 2\) with at least \(\eta_hm/6\) left.
In Lemma~\ref{lem:wrong} the exponent for a disjoint family of
\(C+m\) plans, after the union over lists, is at least
\(\zeta_h m(C+m)/2\). For the individual net values the exponent
is \(2\zeta_h m\) before the union. In each case the density
cost \(c_hm/32\) leaves an exponent of at least \(\zeta_hm/2\)
after counting plans. The probability of hitting the selected tails
is at most \(n(C+m)e^{-\kappa m}\le e^{-\kappa m/2}\).
The explicit bound in Lemma~\ref{lem:copy} is at most
\(R e^{-m/(16L)}\).

The comparison of maxima in Lemma~\ref{lem:up} has exponent
\(\zeta_h m/8\) before the density cost and the union over true
plans and replacement rules. Since the log count is at most
\(2L+O(\ln R)\), the joint error probability, including the tail
events from Lemma~\ref{lem:inputs}(b), is at most \(e^{-m^{1/2}}\)
for large \(m\). The Markov step gives both an exceptional set of
environments and a conditional error outside it of size at most
\(e^{-m^{1/2}/2}\). Thus \(10w_Rm e^{-m^{1/2}/2}+m^{3/4}\)
is smaller than \(l_hm/100\) for every \(h<R\).

For the remaining comparisons, the item differences in
Lemma~\ref{lem:plan} are at most \(20w_R\), and the variables in
the two Hoeffding bounds of Section~\ref{sec:fixed} are bounded by
\(2L\). Deviations \(m^{2/3}\) for sums therefore have exponent
at least \(m^{1/3}/(200L^2)\). Even after the union over all true
plans, scales, labels and bidders, the total exceptional probability
is at most \(e^{-m^{1/4}}\) for large \(m\).
In~\eqref{eq:shift} the error from averaging is at most
\((w_h/\rho_{hk})m^{-1/3}<\delta/(2R)\).

\proofstep{Two own scales for one pool scale}
Take \(\lambda=2\) throughout Section~\ref{sec:oneplan} and
Lemmas~\ref{lem:plan}--\ref{lem:attract}. In particular the two
perturbations in Lemma~\ref{lem:up} together cost at most
\(4tw_Rm\). Apply Lemma~\ref{lem:assign} to \(q_k=|I_k|\) with
\(I_R=I_{R-1}\). For a matched pair \(k,r(k)\), each intervening
scale satisfies \(d_h>|I_h|\), with \(d_h=|I_h|+1\) at least once.
Thus Lemma~\ref{lem:up} loses at most \(\delta\) along the pair,
and Lemma~\ref{lem:attract} charges the resulting weight to the pool
at \(r(k)\). Each pool scale is charged at most twice. The at most
\(\delta R\) unmatched scales each contribute at most
\(m(1+m^{-1/3})\). For every nearly optimal true plan,
\[
 \E[\Psi(A_s)\mid\mathcal E]\le (2+m^{-1/3})\delta Rm.
\]
In Section~\ref{sec:back} take the maximum of \(\Psi(S)\) and zero
over the same maximizing bundles. It still lies in \([0,w_Rm]\).
Lemmas~\ref{lem:copy}, \ref{lem:wrong} and \ref{lem:plan} therefore give
\[
 \E\Psi(S_i)\le (2+m^{-1/3})\delta Rm+
 2m^{2/3}/t+w_Rm\bigl(R e^{-m/(16L)}+e^{-m^{1/4}}\bigr)
 \le3\delta Rm .
\]

\proofstep{Welfare}
We sum as in Proposition~\ref{prop:distribution}. Disjointness gives
\(\sum_i\pool(S_i)\le\pool(M)\), and the exceptional contribution
per bidder is at most \((1+4w_R)m e^{-m^{1/4}}\le m\). Thus
\[
 \frac{\E\sum_i v_i(S_i)}{\E\OPT(v)}
 \le \frac{(1+\delta)(2+\tfrac72\delta n)+3n/R}{(1-\delta)n}
 <\frac{5}{2n}<\frac3n ,
\]
since \(\delta=1/(16n)\) and \(R\ge 2^{20}n\).
\end{proof}

\clearpage
\section{Failed Approaches}\label{app:failed}

Codex first worked on its own and tried to derive a lower bound from
general properties of truthful auctions. More than ten constructions and
reductions later it was stuck. The proof in this paper became possible
only when we pointed it in a different direction
(Section~\ref{app:changed}). This appendix records what failed before.
All attempts concerned deterministic truthful auctions that keep half of
optimal welfare for subadditive bidders. We describe five of them for
three bidders, again called Alice, Bob, and Carol.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{.37\linewidth}p{.55\linewidth}@{}}
\toprule
Attempt & Why it fell short \\
\midrule
Reading a hidden string from a menu & An auction can keep half the
optimum and hide the whole string \\
Splitting the auction into protocols for pairs & Separate protocols can
still coordinate the allocation \\
Contradictory prices & One more bit removes the contradiction \\
Valuations with few values & Some of the proposed hard inputs have good
truthful auctions \\
Comparing several reports of one bidder & Whenever this method works, one
report already suffices \\
\bottomrule
\end{tabular}
\end{center}

They all met the same obstacle. Polynomial communication limits the
number of different menus (Lemma~\ref{lem:menus}). Yet a single menu can
still set exponentially many prices, and these need not follow any
simple pattern. We tried to restrict such price lists directly and never
covered all of them.

\subsection{Reading a hidden string from a menu}\label{app:string}

Suppose that Bob's valuation encodes a string \(x\) of exponential
length. If every truthful auction that keeps half the optimum had to
reveal \(x\) in Alice's menu, then a short conversation could not
determine her menu. Is \(x\) necessarily revealed?

Divide the items into eight blocks of equal size. Let every nonempty
bundle be worth \(h\) or \(2h\) to Bob. It is worth \(h\) if it misses a
block or has fewer than \(m/2\) items, and \(2h\) if it meets all eight
blocks and has more than \(m/2\) items. For each remaining bundle, one
bit of \(x\) chooses between \(h\) and \(2h\). The valuation is monotone.
It is subadditive because any two nonempty bundles are together worth at
least \(2h\).

Now label the blocks by three bits. Alice may receive only items from
blocks with the same first bit, Bob only items from blocks with the same
second bit, and Carol only items from blocks with the same third bit. The
auction chooses the best allocation of this form and charges VCG
payments, so it is truthful. It keeps half the optimum, because each
bidder can keep the better half of her optimal bundle. What does Alice
pay for a bundle \(S\)? Some block has the other first bit and also lies
outside the half that Carol uses. Bob can take this block. It is worth
\(h\) to him, and he cannot get more, since every bundle he may receive
misses a block. Alice therefore pays only for the loss that \(S\) causes
to Carol, and her menu reveals nothing about \(x\).

\subsection{Splitting the auction into protocols for pairs}\label{app:pairs}

Each pair of bidders can compute the menu of the third with polynomial
communication~\cite[Theorem~2.7]{rtwz24}. A truthful auction thus yields
three protocols for two bidders each. Apart from a small fraction of the
inputs, their three transcripts together determine an allocation that
keeps half the optimum. We looked for inputs on which three protocols
that exchange no messages with each other cannot agree.

They can agree more often than we had expected. Suppose that Alice's own
valuation leaves only polynomially many possible valuations for Bob and
for Carol. She sends both of them the same table, which contains a good
allocation for every combination. Bob replies with a row and Carol with a
column, and the allocation is fixed. A different strategy works whenever
each pair can find its own best allocation. Summed over the three pairs,
the optimal allocation counts every bidder twice, so the best pair
obtains at least two thirds of the optimum. Hard inputs would have to
defeat all such strategies at once. We found none.

\subsection{Contradictory prices}\label{app:prices}

Next we looked for inputs on which a single menu would have to satisfy
two incompatible price comparisons. Consider two items \(a\) and \(b\),
and let Carol value nothing.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
& \(\{a\}\) & \(\{b\}\) & \(\{a,b\}\) \\
\midrule
Alice, first valuation & 3 & 5 & 6 \\
Alice, second valuation & 5 & 6 & 11 \\
Bob & 6 & 17 & 23 \\
\bottomrule
\end{tabular}
\end{center}

Bob either has the valuation in the table or values nothing. Suppose that
Alice faces the same menu in both cases. With her first valuation she
must receive \(a\). A bundle that contains \(b\) leaves welfare of at most
11 in the first case, where 23 is possible, and an empty bundle leaves
nothing in the second. With her second valuation she must receive \(b\).
Both items together leave 11 in the first case, and without \(b\) she gets
at most 5 of the possible 11 in the second. Her first choice requires
that \(b\) cost at least 2 more than \(a\). Her second requires that it
cost at most 1 more. No menu satisfies both.

One more bit resolves the conflict. Bob says whether he values anything.
If he does, he receives both items, and otherwise Alice does. We found no
way to combine many such conflicts so that removing them all takes a long
conversation.

\subsection{Valuations with few values}\label{app:few}

Perhaps hard inputs exist among valuations that take only a few integer
values. For values in \(\{0,1,2\}\) they do not. Fix an order of the
items. The auction considers every way to give an initial segment to one
bidder and the remaining items to another, chooses the best, and charges
VCG payments. The bidders report their values for these segments, which
takes \(O(m)\) bits.

Why does this auction keep half the optimum? Let \(h\) be the largest
value that any bidder has for all items together. One of the splits gives
her everything, so only an optimum above \(2h\) needs an argument. In
that case at least two bidders value their optimal bundles at \(h\), and
a split worth \(h+1\) suffices. Let \(P\) be the shortest initial segment
that some bidder values at \(h\), and let \(e\) be its last item. Suppose
that no split of the items into \(P\) and the rest is worth \(h+1\).
Then every bidder other than this one values the rest at zero. One of
them values all items at \(h\), hence by subadditivity also \(P\), so the
first bidder values the rest at zero as well. By subadditivity again, no
bidder can reach \(h\) without \(e\). The two optimal bundles worth
\(h\) would both contain \(e\), which is impossible because they are
disjoint.

For larger values, our bounds covered only auctions that maximize welfare
over a fixed set of allocations. A truthful auction can choose its
allocation in many other ways.

\subsection{Comparing several reports of one bidder}\label{app:reports}

Finally, we fixed Alice's menu and considered a finite set of pairs of
valuations of Bob and Carol that all lead to it. For a pair \(e\), let
\(A_e(D)\le W\) be the largest welfare that Bob and Carol can obtain from the
items outside \(D\). We hoped that several reports of Alice together
would rule out every price list. In fact, one report would be enough.

Let \(x\) be a monotone valuation of Alice with values in \([0,W]\) and
\(x(\varnothing)=0\). If she reports \(x\) and receives \(D\), the optimum
exceeds twice the welfare by at most
\[
 L(x,D)=\max_{e,R}\{x(R)+A_e(R)-2A_e(D)\}-2x(D).
\]
The auction keeps half the optimum for every \(e\) exactly when this
number is at most zero. For a monotone price list \(p\) with values in
\([0,W]\) and \(p(\varnothing)=0\), set
\(F_p(D)=\frac12\max_{e,R}\{p(R)+A_e(R)-2A_e(D)\}\). The map from \(p\) to
\(F_p-F_p(\varnothing)\) is continuous and leads to another such price
list. By \technique{Brouwer's fixed-point theorem} some \(p\) is mapped
to itself. Put \(\lambda=2F_p(\varnothing)\). Read as a valuation, this
\(p\) satisfies \(L(p,D)=\lambda\) for every \(D\). Read as a price list,
it serves every other valuation \(x\) at least as well. If \(D\) gives
Alice her highest utility \(u=x(D)-p(D)\ge0\), then \(x(R)\le u+p(R)\)
for every \(R\), and therefore \(L(x,D)\le\lambda-u\le\lambda\).

If \(\lambda\le0\), the price list \(p\) keeps half the optimum for every
report. If \(\lambda>0\), the single report \(p\) rules out every bundle.
Comparing several reports adds nothing. In the example of
Section~\ref{app:prices}, one additive valuation, with \(a\) worth 4 and
\(b\) worth 5, already shows the conflict. The argument leaves two
openings for a proof. The valuation \(p\) need not be subadditive, and we
assumed that the set of pairs \(e\) stays the same for all of Alice's
reports.

\subsection{The turning point}\label{app:changed}

All of these attempts asked why every truthful auction must produce
complicated menus. Each one failed for a reason of its own, and still
Codex kept returning to the same question. It did not find the way out by
itself.

The way out came from us. We told Codex to look at what others had
recently proved about this problem and at papers on Hexagon, and to try
to carry the ideas over. The question then became a different one. If a menu
carries little information, can we choose valuations under which a bidder
who wants her own valuable items must also compete for many common items?

Three sources supplied what had been missing. Qiu and
Rubinstein~\cite{qr26} hide information behind random names and turn
utility maximization into a prediction. Agrawal~\cite{agr26} uses items
that no bidder needs. This preprint appeared only after the attempts
above. Farhadi~\cite[Section~4]{far26} shows that a few bits of
communication cannot answer lookups in random tables, which suggested
spreading the information over many names. With these ingredients the
problem splits into steps that information theory, concentration bounds,
and utility maximization can handle one at a time. The contradiction in
welfare then comes from the pool, since each of its items can go to only
one bidder.

After our hint the proof for four bidders took less than an hour. The
hint was decisive, and three other things helped. The failed attempts had
shown which constructions a simple auction evades and which reductions
are too weak. The new papers offered the missing tools, and Agrawal's had
not yet appeared at the time of the earlier attempts. And once the direction was clear, Codex could develop several
parts of the proof in parallel.

We take a broader lesson from this experience. Given a promising
direction, AI systems can carry out intricate constructions, long
derivations, searches for counterexamples, and checks very quickly. It
remains hard for them to recognize which paper on a seemingly different
problem holds the missing idea. Here people supplied that judgment, and
the AI systems turned it into a proof. We cannot know what would have
happened otherwise. The repeated failures above suggest that Codex would
have stayed with menus and reductions for much longer, and that it might
still be stuck.

\end{document}